\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\pmk}{\mathfrak{m}}
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\Fac}{\mathcal{F}}
\newcommand{\jc}{\bar{\jmath}}
\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\op}{\mathrm{op}}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}   
\newcommand{\leanmodules}{94}       
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics} (folder \leanname{one-factorizations/lean})}
\newcommand{\leanfilestatement}{\leanname{Challenge.lean}}
\newcommand{\leanfilesolution}{\leanname{Solution.lean}}
\newcommand{\leanordered}{\leanname{Statement.orderedStatement}}
\newcommand{\leanunordered}{\leanname{Statement.unorderedStatement}}
\newcommand{\leannumordered}{\leanname{numOrdered}}
\newcommand{\leannumunordered}{\leanname{numUnordered}}
\newcommand{\leanfilefinal}{\leanname{OneFactorizations/Final.lean}}
\newcommand{\leantheorem}{\leanname{OneFactorizations.oneFactorizations_asymptotic}}
\newcommand{\leanfoldermiddle}{\leanname{OneFactorizations/MiddleDegree}}
\newcommand{\leanmiddle}{\leanname{OneFactorizations.MiddleDegree.tendsto_dlt}}
\newcommand{\leanfoldersparse}{\leanname{OneFactorizations/SparseUpper}}
\newcommand{\leansparse}{\leanname{OneFactorizations.SparseUpper.card_regs_le_sparse}}
\newcommand{\leanfilecheck}{\leanname{check.sh}}

\pdftrailerid{}
\hypersetup{pdftitle={An asymptotic formula for the number of one-factorizations of the complete graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Counting one-factorizations]{An asymptotic formula for the number of\\ one-factorizations of the complete graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A one-factorization of the complete graph $K_N$, $N=2n$, is a partition of its edges into $N-1$ perfect matchings; it is the same thing as a schedule of a round-robin tournament for $N$ teams. Let $d=N-1$. The best two-sided estimate we know of determined the logarithm of the number of one-factorizations up to an error $o(N^2)$ (lower bound by Ferber, Jain and Sudakov, upper bound by Linial and Luria). We prove that the number of one-factorizations with numbered matchings is
\[
 (1+o(1))\,2^{n-1}\e^{n/2-2/3}\Bigl(\frac{d!^{\,2}}{d^{d}}\Bigr)^{n},
\]
and that a uniformly random schedule, apart from its last $h$ rounds for any $h\to\infty$, is close in total variation to the schedule obtained by choosing one admissible round at a time uniformly at random. The upper bound compares a uniformly random schedule with the random greedy one through their relative entropy. The formula agrees with a numerical prediction implicit in work of Hasheminezhad and McKay. The formula needs the number of regular graphs in two cases only; both are known, and short proofs are given in an appendix. The formula has also been proved in Lean~4, without any hypothesis.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}
Suppose that $N=2n$ teams are to play a round-robin tournament: there are $d=N-1$ rounds, in each round every team plays exactly one match, and every two teams meet exactly once. In graph language a round is a perfect matching of the complete graph $K_N$, and the whole schedule is a \emph{one-factorization} of $K_N$, a partition of its edges into perfect matchings. How many schedules are there?

The teams are labelled. We count schedules in which the rounds are numbered $1,\dots,d$ and call the number $\Col(K_N)$; it is also the number of proper edge colourings of $K_N$ with the colours $1,\dots,d$. Forgetting the order of the rounds divides the number by $d!$.

\begin{maintheorem}\label{thm:main}
As $n\to\infty$, with $N=2n$ and $d=N-1$,
\begin{equation}\label{eq:main}
 \Col(K_N)=(1+o(1))\,2^{n-1}\,\e^{n/2-2/3}\left(\frac{d!^{\,2}}{d^{d}}\right)^{n}.
\end{equation}
The number of one-factorizations without an order on the matchings is obtained by dividing the right side by $d!$.
\end{maintheorem}

The second statement concerns the obvious way of building a schedule: choose a first round uniformly at random, then a second round uniformly among the perfect matchings that avoid the first, and so on. The procedure may get stuck; we then say that it fails.

\begin{maintheorem}\label{thm:tv}
Let $h=h(N)\to\infty$ with $h\le d$. The total variation distance between the law of the first $d-h$ rounds built in this way and the law of the first $d-h$ rounds of a uniformly random numbered schedule tends to zero. In particular the procedure survives $d-h$ rounds with probability $1-o(1)$.
\end{maintheorem}

Theorem~\ref{thm:tv} allows one to transfer to a uniformly random schedule any property which the random construction has with high probability before its last $h$ rounds. For instance it gives the following.

\begin{maincorollary}\label{cor:union}
Let $j=j(N)$ with $j\to\infty$ and $d-j\to\infty$, and fix any $j$ of the $d$ round numbers. In a uniformly random schedule, the total variation distance between the law of the graph formed by the matches of these rounds and the uniform law on $j$-regular graphs tends to zero.
\end{maincorollary}

\subsection{Small cases}
Table~\ref{tab:values} compares the known numbers of unordered one-factorizations with the value of the formula. The values for $N\le14$ are exact \cite{OEIS} (the case $N=14$ is due to Kaski and \"Osterg\aa rd \cite{KO}); the value for $N=16$ is an estimate obtained by Dinitz, Garnick and McKay \cite{DGM} from partial search, published without an error bar.

\begin{table}[ht]
\centering
\begin{tabular}{r l l r}
\toprule
$N$ & number of unordered one-factorizations & formula \eqref{eq:main} divided by $d!$ & exact/formula\\
\midrule
4 & $1$ & $0.827$ & $1.209$\\
6 & $6$ & $7.50$ & $0.800$\\
8 & $6240$ & $5450$ & $1.145$\\
10 & $1225566720$ & $1.251\times10^{9}$ & $0.980$\\
12 & $252282619805368320$ & $2.508\times10^{17}$ & $1.006$\\
14 & $98758655816833727741338583040$ & $9.851\times10^{28}$ & $1.0025$\\
\midrule
16 & $\approx1.48\times10^{44}$ (estimate) & $1.484\times10^{44}$ & $\approx0.997$\\
\bottomrule
\end{tabular}
\medskip
\caption{Numbers of one-factorizations of $K_N$ and the asymptotic formula.}\label{tab:values}
\end{table}

\subsection{Earlier work}
What was proved before concerns the leading exponential order. Ferber, Jain and Sudakov \cite{FJS} showed that a $d$-regular graph on $N=2n$ vertices with $d\ge(1/2+\eps)N$ has at least $\bigl((1+o(1))\,d/\e^{2}\bigr)^{nd}$ one-factorizations; together with the upper bound of Linial and Luria \cite{LL} this determines $\log\Col(K_N)$ up to $o(N^2)$. For the enumeration of designs see Keevash \cite{KeeCount}. Hou and Zhang \cite{HZ} recently obtained the leading exponential order of the number of resolutions for several classes of regular hypergraphs. Theorem~\ref{thm:main} determines $\Col(K_N)$ up to a factor $1+o(1)$.

The formula \eqref{eq:main} had appeared as a numerical prediction. Hasheminezhad and McKay \cite{HM} studied factorisations of $K_N$ into regular factors of prescribed degrees and proposed, for a range of degrees, an explicit approximation $R'$. For factorisations consisting of some perfect matchings and one remaining regular graph they observed numerically that the ratio of the true number to $R'$ appears to approach a function of the proportion $x$ of matchings, and their figure for $N=12,14$ displays the curve $\e^{-x/6}$. At $x=1$, that is for one-factorizations, $R'$ equals $d!^{\,N}d^{-N(N-1)/2}\e^{(N-2)/4}2^{(N-2)/2}$, and $\e^{-1/6}R'$ is exactly the right side of \eqref{eq:main}. They state neither a theorem nor a conjecture at $x=1$, and their Conjecture~1.2 excludes that range; but the formula, including its constant, can be read off their numerical work. To our knowledge no proof of it had been given.

The corresponding problem for complete bipartite graphs is the enumeration of Latin squares. There a formula with relative error $o(1)$ was conjectured by Eberhard, Manners and Mrazovi\'c (as reported in \cite[Section~4.1]{ADRS}). For Latin rectangles with $k$ rows and $n$ columns, Leckey, Liebenau and Wormald \cite{LLW} proved the formula of Godsil and McKay for all $k=o(n/\log^2 n)$. For Latin squares, proofs were announced in December 2026 by Mineev \cite{Mineev} and by Mira \cite{Mira}. The overall plan of our upper bound follows ideas of Mira; what is taken from \cite{Mira} and what is specific to $K_N$ is listed in Section~\ref{ss:borrowed}.

\subsection{What the proof depends on, and how it has been checked}\label{ss:status}
The proof of Theorem~\ref{thm:main} needs the number of regular graphs on $N$ vertices in two cases only: an asymptotic formula for the degree $n$, and an upper bound for degrees at most $2N^{1/200}$. Both are known: they are contained in work of McKay and Wormald for sparse degrees \cite{MW} and for dense degrees \cite{MWdense}, and of Liebenau and Wormald \cite[Corollary~1.5]{LW} for all degrees. So that the proof does not rest on these general theorems, we give short proofs of the two cases in Appendix~\ref{app:enum}. Theorem~\ref{thm:tv} when $h<N^{1/200}$, and Corollary~\ref{cor:union} when $j<N^{1/200}$, use in addition a theorem of Gao \cite{Gao}.

Theorem~\ref{thm:main} has been formally proved in Lean~4, without any hypothesis; Theorem~\ref{thm:tv} and Corollary~\ref{cor:union} have not been formalised (Section~\ref{sec:formal}).

\emph{Version 2.} In version~1 (\href{https://doi.org/10.5281/zenodo.25554960}{doi:10.5281/zenodo.25554960}) both the written proof and the formal proof of Theorem~\ref{thm:main} assumed the enumeration theorem of Liebenau and Wormald. The two cases which are needed are now proved in Lean, and Appendix~\ref{app:enum} gives the proofs on paper. The statements of Theorems~\ref{thm:main} and~\ref{thm:tv} and of Corollary~\ref{cor:union} are unchanged.

\section{Overview of the proof}\label{sec:overview}

\subsection{Notation}
All graphs are simple and labelled on the vertex set $[N]=\{1,\dots,N\}$, unless multigraphs are mentioned. We write $N=2n$, $d=N-1$, and $\pmk=(N-1)!!$ for the number of perfect matchings of $K_N$. For a regular graph $G$,
\begin{itemize}
\item $Z(G)$ is the number of perfect matchings of $G$;
\item $\Col(G)$ is the number of ordered partitions of its edge set into perfect matchings.
\end{itemize}
A \emph{schedule} is a numbered one-factorization; its matchings are its \emph{rounds}, and the number of a round is also called its \emph{colour}.

The letter $j$ always denotes a degree, and $\jc=d-j$ the degree of the complementary graph. Let $\mu_j$ be the uniform law on $j$-regular graphs, $\mathcal N_j$ their number, and
\[
 z_j=\E_{\mu_j}Z,\qquad P_j=\prod_{i=1}^{j}z_i,\qquad f_j(G)=\frac{\Col(G)}{P_j}\quad(G\ j\text{-regular}),\qquad P_0=1.
\]

\subsection{The heuristic and the difficulty}
Build a schedule round by round and call the remaining graph $G_j$ when its degree is $j$. The number of choices for the next round is $Z(G_j)$. If $G_j$ behaved like a uniform $j$-regular graph and $Z$ were concentrated, then $\Col(K_N)$ would be close to $\prod_{j\le d}z_j=P_d$. We prove that this is indeed so:
\begin{equation}\label{eq:goal}
 \Col(K_N)\sim P_d ,
\end{equation}
and evaluating $P_d$ is a computation (Section~\ref{sec:evaluation}). The difficulty is that the heuristic says nothing about the last rounds, where the graph is sparse, may have no perfect matching, and the fluctuations of $Z$ are of order one.

We therefore cut the schedule at the degree $b=\lfloor N^{1/200}\rfloor$. In the proof of Theorem~\ref{thm:main} the last $b$ colours are never separated: they enter only through the \emph{total} number $\Col(G_b)=P_bf_b(G_b)$. A feature of ordinary graphs which has no bipartite analogue makes this necessary: a regular graph need not have a perfect matching at all.

\subsection{Three estimates}
\begin{itemize}
\item[(a)] \emph{The small block is typical} (Section~\ref{sec:block}). For a uniform $k$-regular graph with $k\to\infty$, $k\le 2b$, we have $\E(f_k-1)^2=o(1)$. The second moment of $\Col$ counts pairs of colourings of one graph; dropping the condition that the graph be simple, it becomes a Gaussian integral of a power of a $k\times k$ permanent, which can be evaluated by Laplace's method.
\item[(b)] \emph{Perfect matching counts are concentrated} (Sections~\ref{sec:moments} to~\ref{sec:concentration}). Uniformly for $b\le j\le d$,
\begin{equation}\label{eq:concoverview}
 \E_{\mu_j}\Bigl|\frac{Z}{z_j}-1\Bigr|=O\bigl(j^{-3/2}+N^{-2}\bigr),
\end{equation}
and for the first $b$ rounds $Z(G)/z_j=1+O((d-j)^2/N)$ for \emph{every} $G$ (Lemma~\ref{lem:nearcomplete}). The exponent $3/2$ matters: these errors are summable. Consequently the uniform graphs of consecutive degrees can be coupled by successive perfect matchings, and along the random construction $\sum_{j>b}|Z(G_j)/z_j-1|\to0$ in probability.

The proof of \eqref{eq:concoverview} has four steps.
\begin{enumerate}
\item With $p=j/d$, the centred edge indicators $a_e=\ind_{\{e\in G\}}-p$ of a random $j$-regular graph satisfy $|\E\prod_{e\in H}a_e|=O(p^{|H|}j^{-\lceil|H|/2\rceil})$ for $p\le\frac12$, with a symmetric bound for $p>\frac12$ (Section~\ref{sec:moments}). The proof exchanges edges and lengthens paths, and it gives the inclusion probabilities and a bound for the norm of the centred adjacency matrix (Section~\ref{sec:incl}).
\item When that norm is small, $\log Z(G)$ equals, up to $O(N^{-4})$, a constant plus a finite combination $\Lambda_G$ of counts of subgraphs with a cycle (Section~\ref{sec:zerofree}).
\item The centred moments show that $\Var_{\mu_j}\Lambda_G=O(j^{-3})$ (Section~\ref{sec:var}).
\item It remains to see that $z_j$ is not much larger than what typical graphs predict, that is $\log z_j\le\log(\pmk p^n)+\E_{\mu_j}\Lambda_G+O(j^{-3/2}+N^{-2})$ (Section~\ref{sec:concentration}). For dense degrees this is direct, since exceptional graphs are extremely rare. For sparse degrees we view a graph counted $Z(G)$ times as a graph of degree $j-1$ plus a perfect matching; the complement of the former is dense, where the second moment of $Z$ is already under control.
\end{enumerate}
\item[(c)] \emph{Logarithms can be compared} (Sections~\ref{sec:zerofree} and~\ref{sec:comparison}). Under the uniform law the graph $G_j$ is the union of $j$ colours of a random schedule, and the concentration under $\mu_j$ says nothing about it. Let $\Fac_j$ be the union of $j$ colours chosen at random from a \emph{fixed} schedule $\Fac$. Then $\sum_{j>b}(\E\log Z(\Fac_j)-\log z_j)\le o(1)+\frac Cb\sum_wX_w(\Fac)$, where the finitely many quantities $X_w(\Fac)$ count short cycles with prescribed repeated colours. The colours matter only through repetitions: a fixed subgraph with $e$ edges which uses $\sigma<e$ colours lies in $\Fac_j$ with probability about $p^{\sigma}$ instead of $p^{e}$, where $p=j/d$. A single repetition is compensated, on average, by the inclusion probabilities under $\mu_j$; the remaining excess adds up to $o(1)$ over $j>b$, except for the contribution of short cycles all of whose colours are repeated, which a particular schedule may contain in large number. This rests again on the fact that $\log Z(H)$ is, up to a negligible error, a finite combination of small subgraph counts of $H$.
\end{itemize}

\subsection{How they combine}
Let $\Qlaw$ be the law of the random construction and $\U$ the uniform law on numbered schedules. Summing over the first $d-b$ rounds gives the exact identity
\[
 \frac{\Col(K_N)}{P_d}=\E_{\Qlaw}\Bigl[f_b(G_b)\prod_{j>b}\frac{Z(G_j)}{z_j}\Bigr]
\]
(a failed construction contributes $0$). The integrand is nonnegative and tends to $1$ in probability by (a) and (b). This gives the lower bound $\Col(K_N)\ge(1-o(1))P_d$.

For the upper bound let $\Ent$ be the relative entropy of the first $d-b$ rounds under $\U$ with respect to $\Qlaw$. The same telescoping, read under $\U$, gives
\[
 \Ent+\log\frac{\Col(K_N)}{P_d}=\E_{\U}\log f_b(G_b)+\sum_{j>b}\E_{\U}\log\frac{Z(G_j)}{z_j}.
\]
The first term is at most $\Ent/2+o(1)$. Indeed, under $\U$ the colours are exchangeable, so the last block can be replaced by either of the first two blocks $G^{(1)},G^{(2)}$ of $b$ rounds, and \emph{two} disjoint blocks are still nearly independent under $\Qlaw$:
\[
 2\,\E_{\U}\log f_b(G_b)=\E_{\U}\log f_b(G^{(1)})f_b(G^{(2)})\le\Ent+\log\E_{\Qlaw}f_b(G^{(1)})f_b(G^{(2)})=\Ent+o(1).
\]
(The use of two early blocks is taken from \cite{Mira}; the entropy argument is ours.) The second term is controlled by (c) with $\Fac$ random: it is at most $o(1)+C\Ent/b$. Hence
\[
 \Ent+\log\frac{\Col(K_N)}{P_d}\le\frac{\Ent}{2}+O\Bigl(\frac{\Ent}{b}\Bigr)+o(1),
\]
and together with the lower bound this forces $\Ent=o(1)$ and \eqref{eq:goal}. Theorem~\ref{thm:tv} is then Pinsker's inequality (Section~\ref{sec:entropy}).

\subsection{Constants}
Throughout, $o(\cdot)$ and $O(\cdot)$ refer to $N\to\infty$. The fixed choices are collected in Table~\ref{tab:constants}.

\begin{table}[ht]
\centering
\begin{tabular}{l l l}
\toprule
symbol & value & role\\
\midrule
$b$ & $\lfloor N^{1/200}\rfloor$ & size of the blocks that are not split\\
$\rho$ & $N^{-2/5}$ & radius of the Laplace neighbourhood in Section~\ref{sec:block}\\
$\eta$ & $10^{-5}$ & zero-free disc $|t|\le j^{\eta}$ in Section~\ref{sec:zerofree}\\
$L$ & fixed, $\eta(L+1)>1200$ & number of Taylor coefficients kept\\
\bottomrule
\end{tabular}
\medskip
\caption{Fixed parameters. The values of $b$ and $\eta$ are not optimised.}\label{tab:constants}
\end{table}

\subsection{What is taken from Mira, and what is specific to the complete graph}\label{ss:borrowed}
The overall plan of the proof of the upper bound follows ideas of \cite{Mira}, and we give complete arguments for the versions we need (Table~\ref{tab:borrowed}).

\begin{table}[H]
\centering
\begin{tabular}{>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}}
\toprule
Ideas taken from \cite{Mira} & Ingredients specific to this paper\\
\midrule
comparison of the first and the last rounds after a random ordering of the colours; the use of two early blocks to compensate for the last rounds & second moment of the number of schedules of a small regular graph, through $\E(\per X)^N$; approximate disjointness of two such graphs\\
\addlinespace
the role of repeated colours on short cycles & the implementation of this compensation through an entropy inequality\\
\addlinespace
Gaussian representation of a matching polynomial and forest interpolation (\cite[Appendix~A]{Mira}; the Gaussian identity is that of Divoux and Wang \cite{DW}) & a zero-free disc of radius a power of the degree, and the passage from all matchings to perfect matchings\\
\addlinespace
 & a bound for the mean deviation of the number of perfect matchings of a random regular graph, uniform over all degrees $\ge N^{1/200}$, through centred moments proved by switchings (for small degrees Gao \cite{Gao} gives the variance); evaluation of the product of expectations and of the constant\\
\bottomrule
\end{tabular}
\medskip
\caption{Origin of the ingredients.}\label{tab:borrowed}
\end{table}

\section{Elementary counting}\label{sec:counting}

\subsection{Matchings avoiding a sparse graph}
\begin{lemma}\label{lem:edge}
Let $m$ be even and let a graph of maximum degree at most $l=o(m)$ be forbidden in $K_m$. For every allowed edge $xy$, the probability that $xy$ belongs to a uniform allowed perfect matching is $m^{-1}\bigl(1+O((l+1)/m)\bigr)$.
\end{lemma}
\begin{proof}
Allowed perfect matchings exist by Dirac's theorem. \emph{Upper bound.} Given a matching containing $xy$, choose an oriented matching edge $uv$ and replace $xy,uv$ by $xu,yv$. At least $m-O(l+1)$ choices give an allowed matching, and each resulting matching arises at most once, since $u,v$ are the partners of $x,y$ in it. \emph{Lower bound.} Given an allowed matching in which $x$ and $y$ are not matched together, let $u,v$ be their partners and replace $xu,yv$ by $xy,uv$. This is allowed unless $uv$ is forbidden, and each matching containing $xy$ arises at most $m$ times. Given the partner $u$ of $x$, at most $l$ choices of the partner $v$ of $y$ make $uv$ forbidden, and by the upper bound on the remaining graph each has probability $O(1/m)$. Since $xy$ itself has probability $O(1/m)$ by the upper bound, we get $1-O((l+1)/m)\le m\,\PP(xy)$, which is the lower bound.
\end{proof}

Applying Lemma~\ref{lem:edge} to the edges to be excluded one at a time shows the following: if $m_0$ edges of $K_m$ are forbidden, forming a graph of maximum degree at most $l=o(m)$, the probability that a uniform perfect matching of $K_m$ avoids them is
\begin{equation}\label{eq:avoid}
 \exp\bigl(-m_0/m+O(m_0(l+1)/m^2)\bigr).
\end{equation}

When the graph is almost complete this gives the number of its perfect matchings, uniformly over all such graphs.

\begin{lemma}\label{lem:nearcomplete}
Uniformly for $0\le\jc\le N^{1/4}$, with $j=d-\jc$, every $j$-regular graph $G$ satisfies
\[
 Z(G)=\pmk\exp\bigl(-\jc/2+O(\jc^{\,2}/N)\bigr),\qquad\text{and consequently}\qquad\Bigl|\frac{Z(G)}{z_j}-1\Bigr|\le\frac{C\,\jc^{\,2}}{N}.
\]
\end{lemma}
\begin{proof}
The graph $G$ is obtained from $K_N$ by forbidding a $\jc$-regular graph, so \eqref{eq:avoid} with $m=N$, $m_0=N\jc/2$, $l=\jc$ gives the first formula (for $\jc=0$ there is nothing to prove). The number $z_j$, an average of such numbers, has the same form.
\end{proof}

\subsection{Incidences}
Counting pairs (a $j$-regular graph, a perfect matching contained in it) in two ways, the second time by removing the matching, gives
\begin{equation}\label{eq:inc}
 \mathcal N_jz_j=\mathcal N_{j-1}z_{N-j},\qquad\text{hence}\qquad \mathcal N_jP_j=\prod_{i=1}^{j}z_{N-i}.
\end{equation}
Indeed the complement of a uniform $(j-1)$-regular graph is a uniform $(N-j)$-regular graph, and $\mathcal N_0=1$.

\subsection{Small degrees}
Let $C_k=\sum_G\Col(G)$, the sum over all $k$-regular graphs; it is the number of ordered $k$-tuples of disjoint perfect matchings.

\begin{lemma}\label{lem:smallcounts}
Uniformly for $k\le 2b$,
\begin{equation}\label{eq:ck}
 C_k=\pmk^{k}\exp\bigl(-k(k-1)/4+O(k^3/N)\bigr),\qquad \mathcal N_kP_k=C_k(1+o(1)),
\end{equation}
and
\begin{equation}\label{eq:mk}
 \mathcal N_k=\frac{(Nk-1)!!}{k!^{N}}\exp\bigl(-(k^2-1)/4+o(1)\bigr)\qquad(k\ge1).
\end{equation}
\end{lemma}
\begin{proof}
When $i$ disjoint matchings have been chosen, the next one must avoid $Ni/2$ edges forming an $i$-regular graph; \eqref{eq:avoid} gives the factor $\pmk\exp(-i/2+O(i^2/N))$, uniformly in the previous choices. Multiplying over $i<k$ gives the first relation. By \eqref{eq:inc}, $\mathcal N_kP_k=\prod_{i\le k}z_{N-i}$, and $z_{N-i}$ is the average over $(i-1)$-regular graphs of the number of perfect matchings of the complement, which is $\pmk\exp(-(i-1)/2+O(i^2/N))$ by the same estimate. This gives the second relation. Formula \eqref{eq:mk} follows from the enumeration theorem of McKay and Wormald \cite{MW}: for $1\le k=o(N^{1/2})$,
\[
 \mathcal N_k=\frac{(Nk-1)!!}{k!^{N}}\exp\Bigl(-\frac{k^2-1}4-\frac{k^3}{12N}+O\Bigl(\frac{k^2}N\Bigr)\Bigr),
\]
and for $k\le2b$ the last two terms are $o(1)$. Only the inequality $\le$ in \eqref{eq:mk} is used below; it is proved in Appendix~\ref{app:enum} (Proposition~\ref{prop:sparse}).
\end{proof}

\begin{remark}\label{rem:uniformtuple}
By the first part of the proof, the random construction gives to each ordered $k$-tuple of disjoint matchings the probability $(1+O(k^3/N))/C_k$, for $k\le 2b$. This is used in Sections~\ref{sec:paths} and~\ref{sec:entropy}.
\end{remark}

\section{The small block}\label{sec:block}

\begin{proposition}\label{prop:block}
Uniformly along $k\to\infty$ with $k\le 2b$,
\[
 \E_{\mu_k}(f_k-1)^2=o(1).
\]
\end{proposition}

By \eqref{eq:ck}, $\E_{\mu_k}f_k=C_k/(\mathcal N_kP_k)\to1$, so only the second moment is needed. The idea is that $\sum_G\Col(G)^2$ counts pairs of edge colourings of one graph, and that such a pair can be described vertex by vertex: each vertex records which colour of the second colouring goes with each colour of the first. Without the requirement that the graph be simple, these data are counted by a Gaussian integral.

\subsection{Cells}
Let $(\pi_v)_{v\in[N]}$ be permutations of $[k]$ and put
\[
 S_{ij}=\{v:\pi_v(i)=j\},\qquad m_{ij}=|S_{ij}|\qquad(1\le i,j\le k).
\]
Choose a perfect matching on each \emph{cell} $S_{ij}$. If no edge is chosen in two different cells, the union of all cells is a simple $k$-regular graph, the unions over $j$ of the cells $(i,j)$ form one ordered colouring of it, and the unions over $i$ form a second one. Every pair of ordered colourings of one $k$-regular graph arises exactly once in this way. Hence, if $X=(X_{ij})$ has independent standard Gaussian entries and
\[
 I_k=\E(\per X)^N=\sum_{(\pi_v)}\E\prod_{i,j}X_{ij}^{m_{ij}}=\sum_{(\pi_v)}\prod_{i,j}(m_{ij}-1)!!
\]
(a factor is $0$ for odd $m_{ij}$, and $1$ for $m_{ij}=0$), then $I_k$ counts all choices of permutations and cell matchings, and $\sum_G\Col(G)^2$ counts those in which the cells are edge-disjoint.

\begin{lemma}\label{lem:cells}
Let $S_1,\dots,S_s$ be subsets of $[N]$ of even sizes $m_a\ge m_*$, carrying independent uniform perfect matchings $\nu_a$, where $s\le k^2$ and $k^2=o(m_*)$. The probability that no edge lies in two of the matchings is
\begin{equation}\label{eq:cellprob}
 \exp\Bigl\{-\bigl(1+O(k^2/m_*)\bigr)\sum_{a<c}\binom{|S_a\cap S_c|}{2}\frac{1}{m_am_c}\Bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
Exclude, one at a time, the events $\{e\in\nu_a\cap\nu_c\}$. We show that, conditionally on the previous exclusions, the next event has probability $(1+O(k^2/m_*))/(m_am_c)$; multiplying the complements then gives \eqref{eq:cellprob}. Conditionally on the previous exclusions and on all matchings but $\nu_{a'}$, the matching $\nu_{a'}$ is uniform on $S_{a'}$ with a forbidden graph of degree at most $k^2$; so by Lemma~\ref{lem:edge} each edge has conditional probability at most $(1+O(k^2/m_*))/m_{a'}$, and exactly this if the edge is not forbidden. The edge $e$ is forbidden in $\nu_c$ only if it occurs in another matching $\nu_{a'}$ for which the event $\{e\in\nu_c\cap\nu_{a'}\}$ was excluded before; this has probability $O(k^2/m_*)$. Hence $\PP(e\in\nu_c)=(1+O(k^2/m_*))/m_c$. Condition now also on $e\in\nu_c$. The event $\{e\in\nu_a\cap\nu_c\}$ being tested has not been excluded, so $\nu_c$ does not block $e$ in $\nu_a$, and the same argument gives $(1+O(k^2/m_*))/m_a$.
\end{proof}

\subsection{The Gaussian integral}
The global behaviour of the integrand is governed by the following inequality of Hadamard type (compare \cite{CLL}), with the additional information that the extremal matrix is reached monotonically.

\begin{lemma}\label{lem:hadamard}
Let $x$ be a $k\times k$ matrix with nonnegative entries and $c=\|x\|/k$, where $\|x\|$ is the Frobenius norm, and let $\mathbf J$ be the all-ones matrix. Then $\per x\le\per(c\mathbf J)=k!\,c^k$, and $x$ can be joined to $c\mathbf J$ by a path along which $\|x\|$ is constant and $\per x$ does not decrease.
\end{lemma}
\begin{proof}
Replace the squares of the entries of two rows $i,i'$, column by column, by $(1-\tau)x_{il}^2+\tau x_{i'l}^2$ and $\tau x_{il}^2+(1-\tau)x_{i'l}^2$, where $\tau$ increases from $0$ to $1/2$. This keeps $\|x\|$ fixed. We claim that $\per x$ does not decrease. Expanding $\per x$ along these two rows, it is a sum, with nonnegative coefficients, of the expressions $x_{il}x_{i'm}+x_{im}x_{i'l}$. Writing $(x_{il},x_{i'l})=r_l(\cos(\pi/4+\varphi_l),\sin(\pi/4+\varphi_l))$, such an expression equals $r_lr_m\cos(\varphi_l+\varphi_m)$. The operation keeps $r_l$ and replaces $\varphi_l$ by $g(\varphi_l)$ with $g(\varphi)=\frac12\arcsin((1-2\tau)\sin2\varphi)$. The function $g$ is odd and $1$-Lipschitz on $[-\pi/4,\pi/4]$, hence $|g(\varphi_l)+g(\varphi_m)|=|g(\varphi_l)-g(-\varphi_m)|\le|\varphi_l+\varphi_m|$, which proves the claim; applying it to successive values of $\tau$ gives monotonicity along the whole path.

Averaging completely, and repeatedly, the two rows of squares that are farthest apart makes all rows converge to their mean, because the sum of squared distances to the mean is multiplied at each step by at most $1-1/(2k)$. Doing the same with the columns afterwards gives a constant matrix $c\mathbf J$ with $c=\|x\|/k$.
\end{proof}

\begin{lemma}\label{lem:gauss}
Uniformly for $3\le k\le 2b$ (with $N\to\infty$),
\begin{equation}\label{eq:Ik}
 I_k\sim k!^{N}\Bigl(\frac{N}{\e k}\Bigr)^{Nk/2}2^{k-1/2}\Bigl(1-\frac1{k-1}\Bigr)^{-(k-1)^2/2}.
\end{equation}
Moreover, under the probability on $(\pi_v)$ proportional to the terms of $I_k$, outside an event of probability at most $\exp(-N^{1/10})$ one has, for all $i\ne i'$, $j\ne j'$,
\begin{equation}\label{eq:typical}
 m_{ij}=\frac Nk\bigl(1+O(N^{-1/10})\bigr),\qquad |S_{ij}\cap S_{i'j'}|=\frac{N}{k(k-1)}\bigl(1+O(N^{-1/10})\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Substituting $X=\sqrt{N/k}\,x$ gives
\[
 I_k=k!^{N}\Bigl(\frac{N}{\e k}\Bigr)^{Nk/2}\Bigl(\frac{N}{2\pi k}\Bigr)^{k^2/2}\int_{\mathbb R^{k\times k}}\e^{NF(x)}\dif x,\qquad F(x)=\log\frac{|\per x|}{k!}-\frac{\|x\|^2-k^2}{2k},
\]
where $\|x\|$ is the Frobenius norm. Let $\mathbf J$ be the all-ones $k\times k$ matrix.

\emph{The local behaviour.} The gradient of $F$ vanishes at $\mathbf J$. The second differential of $\log\per$ at $\mathbf J$ in the direction $U$ is
\[
 \frac{(\sum U_{ij})^2-\|U\ind\|^2-\|U^{\T}\ind\|^2+\|U\|^2}{k(k-1)}-\frac{(\sum U_{ij})^2}{k^2}.
\]
It follows that $-\dif^2F(\mathbf J)$ has eigenvalue $2/k$ on the $(2k-1)$-dimensional space of matrices $(u_i+v_{j})$, and eigenvalue $(k-2)/(k(k-1))\ge 1/(2k)$ on its orthogonal complement. For the remainder, $\per x/k!$ is the average over $\sigma$ of $\prod_i x_{i\sigma(i)}$, and $\sum_i|U_{i\sigma(i)}|\le\sqrt k\,\|U\|$. Hence, for $\|x-\mathbf J\|\le\rho=N^{-2/5}$, the average is $1+o(1)$, its derivatives of order $m\le3$ in the direction $U$ are $O((\sqrt k\,\|U\|)^m)$, and the third order Taylor remainder of $F$ is at most $Ck^{3/2}\|x-\mathbf J\|^3$; note that $Nk^{3/2}\rho^3=o(1)$.

\emph{A global bound on the nonnegative orthant.} Let $x\ge0$ and $c=\|x\|/k$. By Lemma~\ref{lem:hadamard},
\begin{equation}\label{eq:perbound}
 F(x)\le F(c\mathbf J)=k\Bigl(\log c-\frac{c^2-1}{2}\Bigr)\le0.
\end{equation}
Joining $c\mathbf J$ to $\mathbf J$, along which $F$ again increases, we obtain a path from $x$ to $\mathbf J$ along which $F$ does not decrease. If $\|x-\mathbf J\|>\rho$, this path crosses the sphere of radius $\rho$, where the local expansion applies. Hence $F(x)\le-\rho^2/(8k)$ outside the ball of radius $\rho$.

\emph{Signs.} For general $x$, $|\per x|\le\per|x|$ and $\|x\|=\||x|\|$, where $|x|$ is the matrix of absolute values. Suppose $\||x|-\mathbf J\|\le\rho$. If the sign matrix of $x$ is of the form $(\alpha_i\beta_j)$, then $|\per x|=\per|x|$; there are $2^{2k-1}$ such patterns. Otherwise some $2\times2$ submatrix of signs has product $-1$, and pairing the permutations that use one diagonal of it with those using the other shows that $|\per x|\le(1-(2-o(1))/(k(k-1)))\per|x|$, since all products of $k$ entries of $|x|$ are $1+o(1)$. In that case $F(x)\le F(|x|)-k^{-2}$. Call $x$ \emph{good} if $|x|$ lies in the ball and the signs have the product form. Then $F(x)\le-\rho^2/(8k)$ for every $x$ that is not good.

\emph{Integration.} For $\|x\|\le4k$, volume and normalisation cost $\exp(O(k^2\log N))$, while $N\rho^2/(8k)\ge N^{1/8}$; the integral over points that are not good is negligible there. For $\|x\|>4k$, \eqref{eq:perbound} gives $F(x)\le-\|x\|^2/(4k)$, and the Gaussian tail is negligible. On each of the $2^{2k-1}$ good regions the integral is the same; the Taylor error is $o(1)$, and the Gaussian mass outside the ball is exponentially small because $2k^3/N=o(\rho^2)$. With the eigenvalues above, the contribution of one region, including the factor $(N/2\pi k)^{k^2/2}$, is asymptotic to $2^{-(2k-1)/2}(1-1/(k-1))^{-(k-1)^2/2}$. Multiplying by $2^{2k-1}$ gives \eqref{eq:Ik}.

\emph{Typical permutations.} Every term $\E\prod_{i,j}X_{ij}^{m_{ij}}$ of $I_k$ is nonnegative, and the sum of the terms over a set of bad $(\pi_v)$ is at most the expectation of the corresponding sum of products of absolute values. Where $|x|$ lies in the ball, this sum of products is $(\per|x|)^N$ times the probability of the bad event for independent permutations with weights proportional to $\prod_i|x_{i\pi(i)}|$. For these, the events $\{\pi(i)=j\}$ and $\{\pi(i)=j,\pi(i')=j'\}$ have their uniform probabilities up to a factor $1+O(k\rho)$, and $k\rho=o(N^{-1/10})$. Chernoff's inequality, with a union bound over $k^4$ events, bounds the probability of violating \eqref{eq:typical} by $\exp(-cN^{4/5}/k^2)$, which also absorbs the factor $2^{k^2}$ for the sign patterns. Outside the ball, \eqref{eq:perbound} and the path argument make the integral negligible. This proves the last assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:block}]
In every nonzero term all $m_{ij}$ are even. On the event \eqref{eq:typical} there are $k^2(k-1)^2/2$ unordered pairs of cells that can intersect; hence the sum in \eqref{eq:cellprob} is $k^2/4+o(1)$, and the error factor $O(k^2/m_*)$ contributes $o(1)$. The exceptional event of Lemma~\ref{lem:gauss} is negligible even compared with $\e^{-k^2/4}$. Therefore
\[
 \sum_G\Col(G)^2=I_k\exp(-k^2/4+o(1)).
\]
Now $\E_{\mu_k}f_k^2=\mathcal N_k\sum_G\Col(G)^2/(\mathcal N_kP_k)^2$. Insert \eqref{eq:ck}, \eqref{eq:mk} and \eqref{eq:Ik}, using in \eqref{eq:mk} only the upper bound, and use $(m-1)!!=\sqrt2\,(m/\e)^{m/2}(1+O(1/m))$ for even $m$. All powers of $N$ and all factors $\sqrt2$, $2^k$ cancel and
\[
 \E_{\mu_k}f_k^2\le(1+o(1))\exp\Bigl(\frac14-\frac k2\Bigr)\Bigl(1-\frac1{k-1}\Bigr)^{-(k-1)^2/2}.
\]
The logarithm of the right side is $O(1/k)+o(1)$. Hence $\E_{\mu_k}f_k^2\le1+o(1)$, and since $\E_{\mu_k}f_k\to1$ this gives the claim.
\end{proof}

\section{Centred moments of a random regular graph}\label{sec:moments}

This section and the next four prove that the number of perfect matchings of a random regular graph is concentrated. Everything rests on one estimate for the law $\mu_j$, proved in this section by exchanging edges. We write $\E_j$ for the expectation under $\mu_j$, so that the graph $G$ has law $\mu_j$, and
\[
 p=\frac jd,\qquad q=1-p,\qquad A_e=\ind_{\{e\in G\}},\qquad a_e=A_e-p
\]
for an edge $e$ of $K_N$. For a set $H$ of edges of $K_N$ we put $a_H=\prod_{e\in H}a_e$, with $a_\varnothing=1$, and we put $p_*=\min(p,q)$, $j_*=\min(j,d-j)$. Constants $C$ depend only on the fixed graphs and integers named in a statement.

\begin{proposition}\label{prop:moments}
For every $k$ there is $C$ such that for all even $N$, all $1\le j\le d-1$ and every set $H$ of at most $k$ edges,
\begin{equation}\label{eq:moment}
 |\E_j\,a_H|\le C\,p_*^{|H|}\,j_*^{-\lceil |H|/2\rceil}.
\end{equation}
\end{proposition}

If the edges were independent, the left side would be $0$. In a regular graph one loses a factor of order $1/j$ for every two edges. The proof gains these factors one at a time: exchanging two edges rewrites the moment of $H$ as that of a set in which one edge of $H$ is replaced by a path with three edges, up to error terms which are small because every row of the centred adjacency matrix sums to zero. A long enough path then makes the moment negligible. For dense degrees ($\min(j,d-j)\ge N/\log N$) estimates of this kind, in general with a weaker exponent, are contained in the work of Sah and Sawhney \cite[Proposition~2.7 of the arXiv version]{SS}; we need all degrees.

Taking complements changes $a_e$ into $-a_e$ and $j$ into $d-j$. So it suffices to treat $1\le j\le n-1$, where $p<\frac12$, $p_*=p$ and $j_*=j$. Bounded values of $N$ are absorbed in $C$.

\subsection{A crude bound}
The first lemma says that containing $F$ costs at least the right power of $p$. It follows from one exchange per edge.

\begin{lemma}\label{lem:crude}
If $F$ is a set of at most $N/16$ edges then $\mu_j(F\subset G)\le(8p)^{|F|}$, and consequently $\E_j|a_F|\le(9p)^{|F|}$.
\end{lemma}
\begin{proof}
If $j>N/8$ then $8p>1$ and there is nothing to prove. Let $j\le N/8$, let $E$ be a set of edges, $uv\notin E$, and $U$ the set of ends of the edges of $E\cup\{uv\}$, with $|U|\le N/8$. Take $G\supset E\cup\{uv\}$ and an oriented edge $ab$ of $G$ with $a\notin U\cup N_G(u)$ and $b\notin U\cup N_G(v)$; there are at least $Nj-2j(|U|+j)\ge Nj/2$ of them. Replacing $uv,ab$ by $ua,vb$ gives a $j$-regular graph containing $E$ but not $uv$. A graph $G'$ arises in this way at most $j^2$ times, since $a\in N_{G'}(u)$, $b\in N_{G'}(v)$, and $(G',a,b)$ determines $G$. Hence $\mu_j(E\cup\{uv\}\subset G)\le(2j/N)\mu_j(E\subset G)\le 2p\,\mu_j(E\subset G)$. Induction gives the first claim. For the second use $|a_e|\le A_e+p$ and expand.
\end{proof}

\subsection{The norm of the centred matrix, dense degrees}
Let $A$ be the adjacency matrix of $G$, $\mathbf J$ the all-ones matrix and $V=A-p(\mathbf J-I)$. The next lemma is a crude concentration bound; it is useful only when $j$ is at least a power of $N$.

\begin{lemma}\label{lem:hoeffding}
For $1\le j\le d$ and $\tau>0$, $\mu_j(\|V\|_{\op}>\tau)\le 2\cdot 9^N N^{N+2}\e^{-\tau^2/4}$.
\end{lemma}
\begin{proof}
Let $\mathbb P$ be the law of the random graph with independent edges of probability $p$. All $j$-regular graphs have $Nj/2$ edges, so $\mu_j$ is $\mathbb P$ conditioned on $j$-regularity. Now $Nj/2=p\binom N2$ is the mode of the number of edges, so $\mathbb P(e(G)=Nj/2)\ge N^{-2}$. Given $e(G)=Nj/2$ the graph is uniform, and there are at most $N^N$ degree sequences. The regular one is carried by the largest number of graphs: if $\boldsymbol g=(g_1,\dots,g_N)$ is a degree sequence with $g_u\ge g_v+2$, fix all edges except those joining $u$ or $v$ to the set $S$ of vertices adjacent to exactly one of $u,v$. The graphs with these data and degrees $\boldsymbol g$ are obtained by choosing the set of $k$ neighbours of $u$ in $S$, where $2k-|S|=g_u-g_v\ge2$. Passing to $g_u-1$, $g_v+1$ replaces $\binom{|S|}{k}$ by $\binom{|S|}{k-1}$, which is not smaller. Such moves lead from any sequence of sum $Nj$ to the constant one. Hence $\mathbb P(G\text{ is }j\text{-regular})\ge N^{-N-2}$.

It remains to bound $\mathbb P(\|V\|_{\op}>\tau)$. A $\frac14$-net $\mathcal X$ of the unit sphere of $\mathbb R^N$ has at most $9^N$ points, and $\|V\|_{\op}\le2\max_{x\in\mathcal X}|x^{\T}Vx|$ since $V$ is symmetric. Here $x^{\T}Vx=\sum_{u<v}2x_ux_v(A_{uv}-p)$ and $\sum_{u<v}(2x_ux_v)^2\le2$, so Hoeffding's inequality gives $\mathbb P(|x^{\T}Vx|>\tau/2)\le2\e^{-\tau^2/4}$.
\end{proof}

\subsection{Centring and switching}
The row sums of $V$ vanish. Let $V_0\subset[N]$ and let $f$ be a function of $G$ unchanged by the relabellings which fix $V_0$ pointwise. Then, for $x\in V_0$ and distinct $a,c\notin V_0$,
\begin{align}
 (N-|V_0|)\,\E_j[f\,a_{xa}]&=-\sum_{y\in V_0\setminus\{x\}}\E_j[f\,a_{xy}],\label{eq:pend}\\
 (N-|V_0|)(N-|V_0|-1)\,\E_j[f\,a_{ac}]&=\sum_{\substack{x,y\in V_0\\ x\ne y}}\E_j[f\,a_{xy}].\label{eq:free}
\end{align}
The first is the vanishing of the row of $x$, all vertices outside $V_0$ playing the same role. For the second, the vanishing of the rows gives $\sum_{a\ne c\notin V_0}a_{ac}=-\sum_{a\notin V_0,\,x\in V_0}a_{xa}=\sum_{x\ne y\in V_0}a_{xy}$.

Now let $u,v,a,b$ be distinct, and let $\Psi$ be a function of the edges other than $uv,ab,ua,vb$. Exchanging $\{uv,ab\}$ and $\{ua,vb\}$ is a bijection between $j$-regular graphs, so with $x_1,x_2,x_3,x_4$ the indicators of $uv,ab,ua,vb$ we have $\E_j[\Psi\,x_1x_2(1-x_3)(1-x_4)]=\E_j[\Psi\,x_3x_4(1-x_1)(1-x_2)]$, that is
\[
 \E_j\bigl[\Psi\,(x_1x_2-x_3x_4+(x_1+x_2)x_3x_4-x_1x_2(x_3+x_4))\bigr]=0.
\]
Writing $x_i=p+\bar x_i$, this becomes
\begin{equation}\label{eq:switch}
\begin{aligned}
 \E_j\Bigl[\Psi\bigl(&pq(\bar x_1+\bar x_2-\bar x_3-\bar x_4)+(q-p)(\bar x_1\bar x_2-\bar x_3\bar x_4)\\
 &+(\bar x_1+\bar x_2)\bar x_3\bar x_4-\bar x_1\bar x_2(\bar x_3+\bar x_4)\bigr)\Bigr]=0.
\end{aligned}
\end{equation}

\subsection{The induction}
Fix $j\le n-1$. For an integer $s\ge0$ let $\mathsf S(s)$ be the statement: for every $k$ there is $C$ with $|\E_ja_H|\le Cp^{|H|}j^{-\min(\lceil|H|/2\rceil,s)}$ for all sets $H$ of at most $k$ edges, all $j\le n-1$ and all large $N$. Note that $\mathsf S(s)$ concerns sets of \emph{every} bounded size; this is used below, where the sets grow. Lemma~\ref{lem:crude} gives $\mathsf S(0)$, and Proposition~\ref{prop:moments} is $\mathsf S(s)$ for all $s$. We assume $\mathsf S(s)$ and prove $\mathsf S(s+1)$; only sets with $|H|\ge 2s+1$ need attention.

Put $\beta(m)=Cj^{-\min(\lceil m/2\rceil,s)}$, with $C$ given by $\mathsf S(s)$ for a large enough $k$. Let $\mathcal E$ be a set of $\gamma$ edges with ends in $V_0$, and $e$ an edge with ends in $V_0$. Then
\begin{equation}\label{eq:rep}
 |\E_j[a_\mathcal E a_e]|\le 2p^{\gamma}\beta(\gamma-1).
\end{equation}
Indeed this is clear from $\mathsf S(s)$ if $e\notin\mathcal E$, and if $e\in\mathcal E$ one uses $a_e^2=(q-p)a_e+pq$. (For $\gamma=0$ read $\beta(-1)=\beta(0)$.)

The next lemma says that an edge leaving $V_0$ costs an extra factor of order $p/j$, by \eqref{eq:pend} and \eqref{eq:free}.

\begin{lemma}\label{lem:three}
Let $\nu_0=|V_0|\le N/4$, let $\mathcal E$ be a set of $\gamma$ edges with ends in $V_0$, let $u\in V_0$, let $a,b\notin V_0$ be distinct, and let $y\in V_0\cup\{a\}$. Then
\begin{align}
 |\E_j[a_\mathcal E a_{ua}]|&\le 4\nu_0\,p^{\gamma+1}j^{-1}\beta(\gamma-1),\label{eq:L1}\\
 |\E_j[a_\mathcal E a_{ab}]|&\le 8\nu_0^2p^{\gamma+2}j^{-2}\beta(\gamma-1),\label{eq:L2}\\
 |\E_j[a_\mathcal E a_{ua}a_{yb}]|&\le 4\nu_0\,p^{\gamma+2}j^{-1}\beta(\gamma).\label{eq:L3}
\end{align}
\end{lemma}
\begin{proof}
Note that $1/(N-\nu_0-1)\le 2/(N-1)=2p/j$. Apply \eqref{eq:pend}, resp.\ \eqref{eq:free}, with $f=a_\mathcal E$, and bound each term by \eqref{eq:rep}. For \eqref{eq:L3} apply \eqref{eq:pend} to the new vertex $b$, with the set $V_0\cup\{a\}$ and $f=a_{\mathcal E\cup\{ua\}}$: the sum has $\nu_0$ terms, each at most $2p^{\gamma+1}\beta(\gamma)$ by \eqref{eq:rep}.
\end{proof}

\begin{lemma}\label{lem:rec}
Let $|H|\ge 2s+1$, $uv\in H$, let $V_0$ be a set of bounded size containing the ends of the edges of $H$, and $a,b\notin V_0$. Let $H'$ be obtained from $H$ by replacing the edge $uv$ with the path $ua,ab,bv$. Then
\[
 |\E_ja_H|\le\frac2p\,|\E_ja_{H'}|+32(|V_0|+1)^2\,C\,p^{|H|}j^{-s-1}.
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:switch} with $\Psi=a_{H^-}$, where $H^-=H\setminus\{uv\}$ has $\gamma_0\ge 2s$ edges. One term of \eqref{eq:switch} is $pq\,\E_ja_H$, and one, $\E_j[\Psi\bar x_2\bar x_3\bar x_4]$, is $\E_ja_{H'}$. All the $\beta(m)$ below have $m\ge\gamma_0-1$; since $\gamma_0-1\ge2s-1$ gives $\lceil(\gamma_0-1)/2\rceil\ge s$, they all equal $Cj^{-s}$. Put $\lambda=Cp^{\gamma_0+1}j^{-s-1}$. Lemma~\ref{lem:three} gives, with $\nu_0=|V_0|$, the following bounds.
\begin{center}
\begin{tabular}{l l l}
\toprule
term & estimate used & bound\\
\midrule
$\E_j[\Psi\bar x_2]$ & \eqref{eq:L2}, $\mathcal E=H^-$ & $8\nu_0^2\lambda$\\
$\E_j[\Psi\bar x_3]$, $\E_j[\Psi\bar x_4]$ & \eqref{eq:L1}, $\mathcal E=H^-$ & $4\nu_0\lambda$\\
$\E_j[\Psi\bar x_1\bar x_2]$ & \eqref{eq:L2}, $\mathcal E=H$ & $8\nu_0^2p\lambda$\\
$\E_j[\Psi\bar x_3\bar x_4]$ & \eqref{eq:L3}, $\mathcal E=H^-$, $y=v$ & $4\nu_0p\lambda$\\
$\E_j[\Psi\bar x_1\bar x_3\bar x_4]$ & \eqref{eq:L3}, $\mathcal E=H$, $y=v$ & $4\nu_0p\lambda$\\
$\E_j[\Psi\bar x_1\bar x_2\bar x_3]$, $\E_j[\Psi\bar x_1\bar x_2\bar x_4]$ & \eqref{eq:L3}, $\mathcal E=H$, $y$ the other new vertex & $4\nu_0p\lambda$\\
\bottomrule
\end{tabular}
\end{center}
The first two lines carry the factor $pq\le p$ in \eqref{eq:switch}. So all terms other than the two named ones add up to at most $16(\nu_0+1)^2p\lambda$, and $pq\ge p/2$.
\end{proof}

\begin{proof}[Proof of $\mathsf S(s+1)$, hence of Proposition~\ref{prop:moments}]
Let $|H|\ge 2s+1$. We apply Lemma~\ref{lem:rec} a bounded number of times, each time with $V_0$ the set of ends of the current set of edges and with two new vertices $a,b\notin V_0$; let $c$ be a bound for the resulting factors $32(|V_0|+1)^2$.

\emph{Case $Np^5\le1$.} Here $p$ is so small that no path structure is needed. Apply Lemma~\ref{lem:rec} five times, each time at an arbitrary edge; the set grows by two edges each time. After $k$ applications one has, by induction on $k$ and since $2p\le1$,
\[
 |\E_ja_H|\le p^{|H|}\bigl(kcCj^{-s-1}+(2p)^kCj^{-s}\bigr).
\]
For $k=5$ we have $(2p)^5\le 32/N\le 32/j$.

\emph{Case $Np^5>1$.} Choose $uv\in H$ and put $H^-=H\setminus\{uv\}$. Apply Lemma~\ref{lem:rec} repeatedly, always at the first edge of the path which has replaced $uv$. After $i$ steps the set is $H_i=H^-\cup Q_i$, where $Q_i$ is a path from $u$ to $v$ with $2i$ internal vertices, none of them an end of $H$. Stop at $i=3s+5$, so that the path has $\ell=6s+10$ internal vertices. It is enough to show
\begin{equation}\label{eq:end}
 |\E_ja_{H_{3s+5}}|\le C'p^{|H_{3s+5}|}j^{-s-1},
\end{equation}
since Lemma~\ref{lem:rec} and $2p\le 1$ then give $|\E_ja_{H_i}|\le p^{|H_i|}\bigl((3s+5-i)cC+C'\bigr)j^{-s-1}$ by descending induction on $i$.

Let $V_0$ be the set of ends of $H$ and take disjoint sets $U_1,\dots,U_\ell$ outside $V_0$, each of size $t=\lfloor (N-|V_0|)/\ell\rfloor\ge N/(2\ell)$. By symmetry the moment does not depend on which vertices $v_i\in U_i$ are used as internal vertices of the path. Summing over all choices,
\[
 t^\ell\,\E_ja_{H_{3s+5}}=\E_j\Bigl[a_{H^-}\sum_{v_i\in U_i}a_{uv_1}a_{v_1v_2}\cdots a_{v_\ell v}\Bigr].
\]
The sum is an entry of a product of $\ell+1$ submatrices of $V$, so it is at most $\|V\|_{\op}^{\ell+1}$ in absolute value, and also at most $t^\ell$. Use the first bound when $\|V\|_{\op}\le N^{3/5}$ and the second otherwise, together with Lemma~\ref{lem:crude}:
\[
 |\E_ja_{H_{3s+5}}|\le(9p)^{|H^-|}N^{3(\ell+1)/5}t^{-\ell}+\mu_j(\|V\|_{\op}>N^{3/5}).
\]
By Lemma~\ref{lem:hoeffding} the last term is at most $\exp(-N^{6/5}/5)$, which is negligible since $p,1/j\ge 1/N$. In the first term, $N^{3(\ell+1)/5-\ell}=N^{(3-2\ell)/5}$, while $p^{\ell+1}j^{-s-1}\ge N^{-(\ell+1)/5-s-1}$; and $3-2\ell\le-(\ell+1)-5(s+1)$ because $\ell\ge 5s+9$. This proves \eqref{eq:end}.
\end{proof}

\subsection{Repeated edges}
Second moments lead to products in which an edge occurs more than once. Only the edges occurring once gain a power of $1/j$.

\begin{lemma}\label{lem:repeated}
Consider a product of a bounded number of factors $a_e$ in which $m$ distinct edges occur, $u$ of them exactly once. Its expectation under $\mu_j$, $1\le j\le d-1$, is at most $Cp_*^{m}j_*^{-\lceil u/2\rceil}$ in absolute value.
\end{lemma}
\begin{proof}
Let first $p\le\frac12$. For $k\ge2$ we have $a_e^k=c_ka_e+c'_k$ with $|c_k|\le1$ and $|c'_k|\le p$ (start from $a_e^2=(q-p)a_e+pq$ and use induction). Expand the powers; in each resulting term the surviving edges form a set containing the $u$ single ones, and each missing edge is compensated by a factor $c'_k$. Apply Proposition~\ref{prop:moments}. For $p>\frac12$ take complements.
\end{proof}

\section{Inclusion probabilities and the norm bound}\label{sec:incl}

Two consequences of Proposition~\ref{prop:moments} are used repeatedly: the probability that a random regular graph contains a given graph, to relative precision $O(j^{-2})$, and a bound for the norm of the centred adjacency matrix. The second also holds for unions of colours of a factorization.

\subsection{Inclusion probabilities}
The idea is to write $\ind_{\{e\in G\}}=p+a_e$ and to expand: one edge contributes nothing, two edges contribute exactly computable terms, and three or more edges are negligible by \eqref{eq:moment}.

\begin{lemma}\label{lem:incprob}
Let $F$ be a fixed graph with $e$ edges and $\iota$ pairs of adjacent edges. Uniformly for $1\le j\le d$, with $p=j/d$,
\begin{equation}\label{eq:incprob}
 \mu_j(F\subset G)=p^{e}\Bigl\{1-\iota\Bigl(\frac1j-\frac1d\Bigr)+O(j^{-2})\Bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
For $j=d$ both sides are $1$. Expand $\mu_j(F\subset G)=\E_j\prod_{f\in F}(p+a_f)=\sum_{S\subset F}p^{e-|S|}\E_ja_S$. Here $\E_ja_\varnothing=1$ and $\E_ja_f=0$. For two edges the value is exact: the vanishing of the row sums gives $\E_j[a_fa_g]=-pq/(N-2)$ for adjacent $f\ne g$, and then $(\sum_fa_f)^2=0$ gives $\E_j[a_fa_g]=2pq/((N-2)(N-3))$ for disjoint $f,g$. Since $1/j-1/d=q/(pd)$, an adjacent pair contributes to $\mu_j(F\subset G)/p^e$ the amount $-q/(p(N-2))=-(1/j-1/d)+O(j^{-2})$, and a disjoint pair $O(q/(pN^2))=O(j^{-2})$. For $|S|\ge3$, \eqref{eq:moment} gives $|\E_ja_S|/p^{|S|}\le C(p_*/p)^{|S|}j_*^{-\lceil|S|/2\rceil}$. If $p\le\frac12$ this is at most $Cj^{-2}$. If $p>\frac12$ then $p_*/p\le 2(d-j)/d$ and $j_*=d-j$, so it is at most $C(d-j)^{|S|-\lceil|S|/2\rceil}d^{-|S|}\le Cd^{-2}$.
\end{proof}

\subsection{The norm bound}
For a $j$-regular graph $H$ with adjacency matrix $A_H$, let $Y_H$ be the matrix with zero diagonal and $(Y_H)_{xy}=(A_H)_{xy}/p-1$ for $x\ne y$, and put $B_H=Y_H/N$; the index is omitted when the graph is clear. The row sums of $Y_H$ vanish, and $Y_H=V/p$ with $V=A_H-p(\mathbf J-I)$, so that $\|B_H\|_{\op}=\|V\|_{\op}/(pN)$ with $pN\ge j$. We say that $H$ satisfies the \emph{norm bound} if
\begin{equation}\label{eq:norm}
 \|B_H\|_{\op}\le j^{-1/3}.
\end{equation}

Fix an ordered one-factorization $\Fac$ of $K_N$ and let $\Fac_j$ be the union of a uniformly random set of $j$ of its $d$ colours. This random $j$-regular graph is studied in Section~\ref{sec:comparison}.

\begin{lemma}\label{lem:norm}
Let $c>0$ and $K$ be fixed. Uniformly for $j\ge b/2$,
\[
 \mu_j\bigl(\|B_G\|_{\op}>c\,j^{-1/3}\bigr)=O(N^{-K}),
\]
and for $\Fac_j$ in place of $G$ the same bound holds, uniformly in $\Fac$.
\end{lemma}
\begin{proof}
It suffices to show that $\E\tr V^{2k}\le C_kNj^k$ for every fixed $k$, since Markov's inequality then bounds the probability by $\E\tr V^{2k}/(cj^{2/3})^{2k}\le C'Nj^{-k/3}$, and $k$ is arbitrary.

\emph{For $\mu_j$.} For $j=d$ we have $B=0$. Let $1\le j\le d-1$; we show the stronger bound $\E_j\tr V^{2k}\le CNj_*^k$. Taking complements changes $V$ into $-V$, so let $p\le\frac12$. The trace is a sum over closed walks of length $2k$ in $K_N$. Let a walk have $v$ distinct vertices and $m$ distinct edges, $u$ of them used once; then $v\le m+1$ and $2m-u\le 2k$. By Lemma~\ref{lem:repeated} its term is at most $Cp^mj^{-\lceil u/2\rceil}$, and there are $O(N^v)$ walks of a given shape. Since $Np\le 2j$,
\[
 N^{m+1}p^mj^{-u/2}\le 2^mN\,j^{m-u/2}\le 2^mNj^k .
\]

\emph{For $\Fac_j$.} Let $\Pi_c$ be the adjacency matrix of colour $c$; then $\sum_c\Pi_c=\mathbf J-I$. Choose each colour independently with probability $p$, with indicators $\xi_c$, and consider $\sum_c(\xi_c-p)\Pi_c$. In the expansion of the expected trace of its $2k$th power, a word of colours contributes only if each of its letters occurs at least twice, and then at most $N(2p)^{\sigma}$ in absolute value, $\sigma$ being the number of distinct letters. As there are at most $C_kd^{\sigma}$ such words and $\sigma\le k$, the total is at most $C_kNj^k$. Conditioning on exactly $j$ colours costs a factor at most $d+1$, since $j=pd$ is the mode of the binomial law; this is absorbed by taking $k$ larger.
\end{proof}

\section{A polynomial and its zero-free disc}\label{sec:zerofree}

Concentration and comparison both use one device: the number of perfect matchings of a regular graph is the value at $t=1$ of a polynomial whose logarithm is, up to a negligible error, a bounded number of its Taylor coefficients, and these are combinations of small subgraph counts.

\subsection{The polynomial}
Let $H$ be a $j$-regular graph, $Y=Y_H$ and $B=B_H=Y/N$ as in Section~\ref{sec:incl}. Let $M$ be a uniform perfect matching of $K_N$ and
\[
 W_H(t)=\E_M\prod_{e\in M}(1+tY_e)=\sum_{k=0}^{n}W_kt^k .
\]
Then $W_H(0)=1$ and $W_H(1)=Z(H)/(\pmk p^n)$, where $p=j/d$. Moreover
\begin{equation}\label{eq:Wk}
 W_k=\frac{\sum\prod_{i=1}^kY_{x_{2i-1}x_{2i}}}{2^kk!\,(N-1)(N-3)\cdots(N-2k+1)},
\end{equation}
the sum over ordered $2k$-tuples of distinct vertices. Distinctness can be removed by M\"obius inversion on set partitions of the $2k$ positions: a partition has the multiplier $\prod_U(-1)^{|U|-1}(|U|-1)!$ over its blocks $U$, and carries the \emph{quotient multigraph} whose vertices are the blocks and whose edges are the $k$ pairs, summed over unrestricted vertex labels. A loop gives zero since $Y_{xx}=0$, and a vertex of degree one gives zero since row sums vanish. So all quotients have minimum degree at least two and at most $k$ vertices.

\subsection{The disc}
\begin{lemma}\label{lem:zero}
Let $\eta=10^{-5}$, $j\ge b$, and let $H$ be $j$-regular with $\|B_H\|_{\op}\le 2j^{-1/3}$. For all large $N$, $W_H$ has no zero on $|t|\le j^{\eta}$ and $\log W_H(t)=O(N)$ there, for the branch vanishing at $0$. Consequently, with $L$ fixed such that $\eta(L+1)>1200$,
\begin{equation}\label{eq:finite}
 \log W_H(1)=\sum_{i=1}^{L}[t^i]\log W_H(t)+O(N^{-4}).
\end{equation}
\end{lemma}

The factor $2$, compared with \eqref{eq:norm}, gives the room needed in Section~\ref{sec:concentration}, where one perfect matching is added to the graph. The last statement follows from the first by Cauchy's estimate, since $j\ge b$.

\emph{Plan of the proof.} Let $R_B(z)=\sum_{S}\prod_{e\in S}zB_e$, the sum over all matchings $S$ of $K_N$, the empty one included, and put $\Omega=zB$. First, $R_B(z)$ is a Gaussian expectation with covariance $\Gamma=\Omega(I+\Omega)^{-1}$ (Lemma~\ref{lem:gaussrep}). Second, a cluster expansion, organised by trees with interpolated covariances $\Gamma_{ac}\Theta_{ac}$, shows that $R_B$ has no zero on a large disc (Lemma~\ref{lem:rook}). Third, a random rescaling of the variable turns $R_B$ into $W_H$. In this subsection and the next two, $j$ and $H$ are as in Lemma~\ref{lem:zero}, $N$ is large and $|z|\le j^{2\eta}$.

\subsection{Gaussian representation}
Let $\Omega=zB$, $\Gamma=\Omega(I+\Omega)^{-1}$ and $g(w)=(1+w)\e^{-w+w^2/2}-1$, so that $g(w)=O(w^3)$. For a complex symmetric matrix $\Sigma$ of small norm let $\E_\Sigma$ be the holomorphic Gaussian expectation with $\E_\Sigma\xi_a\xi_c=\Sigma_{ac}$, defined on monomials by Wick's formula; if $\|\Sigma\|_{\op}\le\delta$ it is realised by $\xi=X_1+\mathrm iX_2$ with real Gaussian $(X_1,X_2)$ of covariance
\begin{equation}\label{eq:real}
 \frac12\begin{pmatrix}2\delta I+\Re \Sigma&\Im \Sigma\\ \Im \Sigma&2\delta I-\Re \Sigma\end{pmatrix},
\end{equation}
whose eigenvalues lie between $\delta/2$ and $3\delta/2$.

\begin{lemma}\label{lem:gaussrep}
Under the assumptions above,
\begin{equation}\label{eq:wick}
 R_B(z)=\det(I+\Omega)^{-1/2}\,\E_\Gamma\prod_{a=1}^N\bigl(1+g(\xi_a)\bigr).
\end{equation}
with the branch of the square root equal to $1$ at $\Omega=0$.
\end{lemma}
\begin{proof}
We have $R_B(z)=\E_\Omega\prod_a(1+w_a)$, by Wick's formula, since the sites occurring in each product are distinct. The row sums of $\Omega$ vanish, so $\sum_aw_a$ has zero covariance with every $w_c$, and we may insert the factor $\e^{-\sum w_a}$. Now $(1+w)\e^{-w}=(1+g(w))\e^{-w^2/2}$. For real positive definite $\Sigma$ of small norm, completing the square gives
\[
 \E_\Sigma\Bigl[\prod(1+g(w_a))\e^{-\sum_aw_a^2/2}\Bigr]=\det(I+\Sigma)^{-1/2}\,\E_{\Sigma(I+\Sigma)^{-1}}\prod(1+g(\xi_a)).
\]
Both sides are analytic in $\Sigma$, so this holds for all complex symmetric $\Sigma$ of small norm, in particular for $\Sigma=\Omega$.
\end{proof}

\subsection{No zeros for the polynomial of all matchings}
\begin{lemma}\label{lem:rook}
Under the assumptions above, uniformly,
\begin{equation}\label{eq:rook}
 R_B(z)\ne0,\qquad\log R_B(z)=o(N).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Bounds for the covariance.} We have $\|\Gamma\|_{\op}\le\delta=4j^{2\eta-1/3}$ and $\max_a\sum_c|\Gamma_{ac}|\le j^{1/20}$. For the second bound note that the absolute row sums of $B$ are at most $2$; expand $\Gamma$ in powers of $\Omega$, use the row sum bound for the first $1000$ powers and, for the tail, that an absolute row sum is at most $\sqrt N$ times the operator norm: $\sqrt N\,j^{-1001/3+1}\to0$ since $j\ge b$. (The number $1000$ is simply large enough for this tail to be negligible.)

\emph{Cluster expansion.} For a nonempty set $S\subset[N]$ let $\omega(S)$ be the joint cumulant of $g(\xi_a)$, $a\in S$, so that
\[
 \E_\Gamma\prod_a(1+g(\xi_a))=\Xi([N]),\qquad\Xi(\mathcal S)=\sum\prod\omega(S_i),
\]
the sum over collections of pairwise disjoint nonempty subsets $S_i$ of $\mathcal S$. We have the forest interpolation formula
\begin{equation}\label{eq:tree}
 \omega(S)=\sum_{T\text{ tree on }S}\ \prod_{ac\in T}\Gamma_{ac}\int_{[0,1]^{|S|-1}}\E_{\Sigma(T,u)}\prod_{a\in S}g^{(\deg_Ta)}(\xi_a)\,\dif u,
\end{equation}
where $\Sigma(T,u)_{ac}=\Gamma_{ac}\Theta_{ac}$ and $\Theta_{ac}$ is the minimum of the parameters $u$ on the path of $T$ from $a$ to $c$ ($\Theta_{aa}=1$). For polynomials in place of $g$: the joint cumulant is the sum over the Wick pairings which connect $S$. Give every pair of the pairing joining two different sites an independent uniform priority; almost surely there is a unique maximal spanning tree. The probability that the pairs of given priorities $u$ forming a tree $T$ are maximal is the product of $\Theta_{ac}$ over the other pairs joining different sites. Summing over the choice of the tree pairs, which accounts for the derivatives, gives \eqref{eq:tree}. The case of entire functions of growth $\e^{C|w|^2}$ follows by Taylor approximation and Gaussian domination.

\emph{Estimates.} The matrix $\Theta=(\Theta_{ac})$ is the average over $\tau\in[0,1]$ of the matrices of the equivalence relations ``joined by edges with parameter at least $\tau$'', hence positive semidefinite with unit diagonal; therefore $\|\Sigma(T,u)\|_{\op}\le\|\Gamma\|_{\op}\le\delta$. By \eqref{eq:real}, on $v$ sites the density of the realisation is at most $3^v$ times that of independent real Gaussians of variance $3\delta/2$. Since $g$ vanishes to order three, Cauchy's estimate on circles of radius $\sqrt{m+1}$ gives
\[
 |g^{(m)}(w)|\le C^{m+1}\sqrt{m!}\,|w|^{\max(3-m,0)}\e^{C|w|^2}.
\]
With $v=|S|$, $\sum_{a\in S}\max(3-\deg_Ta,0)\ge3v-2(v-1)=v+2$, so the integral in \eqref{eq:tree} is at most $C^v\delta^{(v+2)/2}\prod_a\sqrt{(\deg_Ta)!}$. To sum over the sets $S$ containing a given site, place the other sites successively along the tree, dropping distinctness, each at a cost $j^{1/20}$, and divide by $(v-1)!$ for the labelling. By Cayley's formula with prescribed degrees, the sum of $\prod\sqrt{(\deg)!}$ over trees on $v$ labelled sites, divided by $(v-1)!$, is at most $C^v$, because $\sum_{m\ge0}\sqrt{(m+1)!}/m!<\infty$. Hence
\[
 \max_a\sum_{S\ni a}|\omega(S)|\,\e^{2|S|}\le\sum_{v\ge1}C^v\delta^{(v+2)/2}j^{(v-1)/20}=o(1).
\]
By induction on $|\mathcal S|$ one gets $\Xi(\mathcal S)\ne0$ and $|\Xi(\mathcal S\setminus\{a\})/\Xi(\mathcal S)|\le2$: indeed $\Xi(\mathcal S)=\Xi(\mathcal S\setminus\{a\})+\sum_{a\in S\subset\mathcal S}\omega(S)\,\Xi(\mathcal S\setminus S)$, and by induction the sum is $o(1)\,\Xi(\mathcal S\setminus\{a\})$ in absolute value. So $\log\Xi([N])=o(N)$. Also $\log\det(I+\Omega)=o(N)$. By \eqref{eq:wick}, $R_B(z)=\det(I+\Omega)^{-1/2}\,\Xi([N])$, and all quantities are analytic in $z$; this proves \eqref{eq:rook}.
\end{proof}

\subsection{Perfect matchings: proof of Lemma~\ref{lem:zero}}
Let $X$ have the Gamma law with shape $(N+1)/2$ and rate $N/2$. Then
\begin{equation}\label{eq:gamma}
 W_H(t)=\E\,R_B(t/X).
\end{equation}
Indeed a matching of size $k$ is contained in $(N-2k-1)!!$ perfect matchings, so $[t^k]W_H=N^k\frac{(N-2k-1)!!}{(N-1)!!}[z^k]R_B$, while $\E X^{-k}=\prod_{i=1}^k\frac{N}{N-2i+1}=N^k\frac{(N-2k-1)!!}{(N-1)!!}$. Note $\E X^{-k}\le C\e^{k}$ for $k\le n$.

Let $|t|\le j^\eta$. \emph{The part with $|X-1|\ge\frac14$ is exponentially small.} By \eqref{eq:rook} and Cauchy, $|[z^k]R_B|\le\e^{o(N)}j^{-2\eta k}$. For $k\le N/32$ the Gamma law weighted by $X^{-k}$ puts exponentially small mass outside the interval; for $k>N/32$ the factor $(\e j^{-\eta})^k$ suffices.

\emph{The central part.} There $|t/x|\le j^{2\eta}$, and up to a factor independent of $t$ it is the integral of $x^{-1/2}\exp(N\Phi_t(x))$, where
\[
 \Phi_t(x)=\tfrac12(\log x-x+1)+N^{-1}\log R_B(t/x).
\]
The second term is $o(1)$, uniformly for complex $x$ with $|x-1|\le\frac12$, together with its derivatives on smaller discs. By Rouch\'e's theorem there is a unique critical point $x_t=1+o(1)$, analytic in $t$. Shift the segment of integration to $x_t+[-\frac14,\frac14]$; the two connecting pieces are exponentially small. On the new segment $\Re \Phi_t''$ is at most a negative constant, so by Laplace's method the integral is
\[
 (1+o(1))\,x_t^{-1/2}\exp(N\Phi_t(x_t))\Bigl(\frac{2\pi}{-N\Phi_t''(x_t)}\Bigr)^{1/2},
\]
with the branch continuous from $t=0$. Divide by the same expression at $t=0$, where $W_H(0)=1$. Since $\Phi_t(x_t)=o(1)$, the exponentially small parts are negligible relative to it. This gives $W_H(t)\ne0$ and $\log W_H(t)=o(N)$, which is more than claimed, on $|t|\le j^\eta$, proving Lemma~\ref{lem:zero}.\qed

\subsection{Shape of the Taylor coefficients}
In this subsection graphs are multigraphs, and $\homm(F,B)$ is the sum over all maps $\varphi$ of the vertices of $F$ into $[N]$ of $\prod_{uv\in F}B_{\varphi(u)\varphi(v)}$.

The coefficients involve a Gamma variable, whose negative powers are nearly independent in the following sense.

\begin{lemma}\label{lem:invcumulant}
Let $X$ be the variable of \eqref{eq:gamma}. For fixed $\chi$ and bounded integers $k_1,\dots,k_\chi\ge1$, the joint cumulant of $X^{-k_1},\dots,X^{-k_\chi}$ is $O(N^{1-\chi})$.
\end{lemma}
\begin{proof}
For $\chi=1$ the cumulant is $\E X^{-k_1}=O(1)$. Let $\chi\ge2$. Note that for bounded $m$
\[
 \log\E X^{-m}=\sum_{\nu\ge1}\frac{N^{-\nu}}{\nu}\sum_{i'=1}^m(2i'-1)^\nu=\sum_{\nu\ge1}N^{-\nu}p_\nu(m),
\]
where $p_\nu$ is a polynomial of degree at most $\nu+1$ without constant term. For a set $S\subset[\chi]$ take $m=\sum_{s\in S}k_s$, and group the monomials of $p_\nu(\sum_{s\in S}k_s)$ in the variables $k_s$ according to the set $U$ of variables which they involve. This gives $\log\E\prod_{s\in S}X^{-k_s}=\sum_{\emptyset\ne U\subset S}\psi(U)$, where $\psi(U)=O(1/N)$ does not depend on $S$, and in $\psi(U)$ the coefficient of $N^{-\nu}$ vanishes unless $|U|\le\nu+1$. Expanding the exponential of this sum and comparing with the relation between moments and cumulants shows that the joint cumulant of all $\chi$ variables is the sum of the contributions of those families of sets $U$ which cover $[\chi]$ and form a connected hypergraph. Such a family satisfies $\sum_U(|U|-1)\ge\chi-1$, so its total order in $1/N$ is at least $\chi-1$.
\end{proof}

\begin{lemma}\label{lem:templates}
For fixed $i$, $[t^i]\log W_H(t)$ is a fixed finite linear combination of quantities $\homm(F,B)$, where $F$ has $i$ edges and each of its components has minimum degree at least two. The scalar in front of a term with $\chi$ components is $O_i(N^{1-\chi})$ and does not depend on $H$.
\end{lemma}
\begin{proof}
Write $\ell_k=[z^k]\log R_B(z)$. As in the discussion after \eqref{eq:Wk}, the coefficient of $z^k$ in $R_B$ is $\frac1{2^kk!}$ times a sum over distinct vertices, and M\"obius inversion expresses it through quotient multigraphs; loops and vertices of degree one give zero. Since weights and multipliers factorise over components, the exponential formula shows that $\ell_k$ is the sum of the connected terms. By \eqref{eq:gamma}, $W_H(t)=\E\exp\bigl(\sum_k\ell_kt^kX^{-k}\bigr)$ as formal power series up to order $n$, so $[t^i]\log W_H$ is a combination of products $\ell_{k_1}\cdots\ell_{k_\chi}$, $\sum k_s=i$, with the joint cumulants of $X^{-k_1},\dots,X^{-k_\chi}$. Such a cumulant is $O_i(N^{1-\chi})$ by Lemma~\ref{lem:invcumulant}. (We may assume $N\ge2L$, so that all orders up to $L$ are at most $n$.)
\end{proof}

\subsection{Reduction to subgraph counts}
Let $L$ be the fixed integer of Lemma~\ref{lem:zero} and put
\[
 \Lambda_H=\sum_{i=1}^{L}[t^i]\log W_H(t).
\]
For graphs $F,H$ let $\inj(F,H)$ be the number of injective maps $\varphi\colon V(F)\to V(H)$ with $\varphi(F)\subset H$.

\begin{lemma}\label{lem:shape}
There are finitely many simple graphs $F_i$, $i\in\mathcal I$, not depending on $N$ or $j$, each with a cycle, such that for every $j$-regular graph $H$, $1\le j\le d$,
\[
 \Lambda_H=c_0+\sum_{i\in\mathcal I}c_i\inj(F_i,H),
\]
where $c_0$ and the $c_i$ depend only on $N$ and $j$. If $F_i$ has $v$ vertices, $e$ edges and $\chi$ components (isolated vertices included), then
\begin{equation}\label{eq:tpl}
 |c_i|\le CN^{1-\chi}j^{-e}\qquad\text{and}\qquad v+1\le e+\chi .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:templates}, $\Lambda_H$ is a combination of finitely many $\homm(F,B)$, with scalars $O(N^{1-\chi_0})$ when $F$ has $\chi_0$ components. In $\homm(F,B)$ write each entry, for distinct vertices, as $B_{uv}=\frac{d}{Nj}(A_H)_{uv}-\frac1N$; an entry with equal ends vanishes. Expand, and split according to which vertices of $F$ have equal images (no edge may join two such vertices). We obtain a combination of counts $\inj(F',H)$ of simple graphs $F'$, formed by the edges which received $A_H$ after identifying equal vertices and suppressing repeated edges. If $\mu$ edges received the constant and $m$ edges the matrix $A_H$, and $F'$ has $\chi$ components, $v$ vertices and $e$ edges, then the coefficient is $O(N^{1-\chi_0-\mu}j^{-m})$, and $\chi\le\chi_0+\mu$, $e\le m$. So the coefficient is $O(N^{1-\chi}j^{-e})$.

If $F'$ is a forest, write $\inj(F',H)$ as $\homm(F',A_H)=N^{\chi}j^{e}$, which is the same for every $j$-regular graph, minus the injective counts of the proper quotients of $F'$. These have fewer vertices, no more components and no more edges, so the bound on the coefficient is preserved. By induction on the number of vertices we may therefore assume that $F'$ has a cycle, the constants being collected in $c_0$. Then $v-e\le\chi-1$.
\end{proof}

\section{The variance of the subgraph counts}\label{sec:var}

By Lemma~\ref{lem:shape}, the fluctuations of $\Lambda_G$ are those of a few subgraph counts. This section shows that each of them, with its coefficient, has variance $O(j^{-3})$ under $\mu_j$.

\begin{proposition}\label{prop:countvar}
Let $F$ be a simple graph with $v$ vertices, $e$ edges, $\chi$ components and $v+1\le e+\chi$, and let $|c|\le C_0N^{1-\chi}j^{-e}$. Then $\Var_{\mu_j}(c\,\inj(F,G))\le Cj^{-3}$ for $1\le j\le d-1$. Consequently $\Var_{\mu_j}\Lambda_G\le Cj^{-3}$.
\end{proposition}

The last statement follows from Lemma~\ref{lem:shape}. To prove the first, expanding $A_e=p+a_e$ writes $\inj(F,G)$ as a combination of centred counts. A leaf of a centred pattern can be removed exactly, because row sums vanish; a pattern without leaves has at least three edges, and then Lemma~\ref{lem:repeated} already gives $j^{-3}$ for the second moment.

For a set $T$ of edges on the vertex set $[v]$ let
\[
 S_T=\sum_{\varphi}\prod_{f\in T}a_{\varphi f},
\]
the sum over injective maps $\varphi\colon[v]\to[N]$. Say that $T$ has \emph{excess at most $k$} if $|S|\le|V(S)|+k$ for all $S\subset T$, where $V(S)$ is the set of ends of the edges of $S$.

\begin{lemma}\label{lem:centredcount}
Let $1\le j\le d-1$. If $v$ and $t=|T|$ are bounded and $T$ has excess at most $k\ge0$, then
\[
 \Var S_T\le CN^{2v+k}p^{2t}j^{-3}.
\]
\end{lemma}
\begin{proof}
Induction on $v$, for all $T$ and $k$ simultaneously. For $T=\varnothing$ there is nothing to prove.

\emph{No leaf} (isolated vertices are allowed). Then $t\ge3$. Expand $\E_jS_T^2$ over pairs $\varphi,\psi$. Let the two images of $T$ have $\sigma$ common edges and the two images of $[v]$ have $w$ common vertices. By Lemma~\ref{lem:repeated} the expectation is at most $C_1p_*^{2t-\sigma}j_*^{-(t-\sigma)}\le Cp^{2t-\sigma}j^{-(t-\sigma)}$ (for $p>\frac12$ use $p_*=1-p\le p$ and $(1-p)/(d-j)=1/d=p/j$; recall that $t-\sigma\ge0$). There are $O(N^{2v-w})$ such pairs. Since $1/p\le N/j$, their total is at most
\[
 CN^{2v-w}p^{2t-\sigma}j^{-(t-\sigma)}\le CN^{2v}p^{2t}\,N^{\sigma-w}j^{-t},
\]
and $\sigma-w\le k$, as the common edges span at most $w$ vertices.

\emph{A leaf} $x$ with neighbour $u$. Put $T_0=T\setminus\{xu\}$. Summing over the image of $x$ and using that the row of $\psi(u)$ in $V$ vanishes,
\[
 S_T=-\sum_{z\in[v]\setminus\{x,u\}}\ \sum_{\psi\colon[v]\setminus\{x\}\to[N]} a_{\psi(u)\psi(z)}\prod_{f\in T_0}a_{\psi f},
\]
the inner sum over injective $\psi$. If $uz\notin T_0$, the inner sum is $S_{T_0\cup\{uz\}}$ on $v-1$ vertices, with $t$ edges and excess at most $k+1$; induction gives $CN^{2v+k-1}p^{2t}j^{-3}$. If $uz\in T_0$, then by $a^2=(q-p)a+pq$ the inner sum is $(q-p)S_{T_0}+pq\,S_{T_0\setminus\{uz\}}$, on $v-1$ vertices; both excesses are at most $k$, and since $1/(pN)\le 1/j\le 1$ both variances are again at most $CN^{2v+k}p^{2t}j^{-3}$. There are fewer than $v$ terms.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:countvar}]
We have $\inj(F,G)=\sum_{T\subset F}p^{e-|T|}S_T$. Every $T\subset F$ has excess at most $k=e+\chi-1-v\ge0$: a nonempty $S\subset T$ has cyclomatic number $|S|-|V(S)|+c(S)\le e-v+\chi$, where $c(S)\ge1$ is its number of components. Hence, with $t=|T|$ and $p/j=1/d$,
\[
 \Var\bigl(c\,p^{e-t}S_T\bigr)\le CN^{2-2\chi}j^{-2e}p^{2e}N^{2v+k}j^{-3}\le C'N^{1-\chi+v-e}j^{-3}\le C'j^{-3}.
\]
There are boundedly many $T$.
\end{proof}

\section{Concentration of the number of perfect matchings}\label{sec:concentration}

\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le d$,
\begin{equation}\label{eq:conc}
 \E_{\mu_j}\Bigl|\frac{Z}{z_j}-1\Bigr|\le C\bigl(j^{-3/2}+N^{-2}\bigr).
\end{equation}
In particular the sum of the left side over $h_0\le j\le d$ tends to $0$ if $h_0\to\infty$ and $h_0\ge b$. Moreover, for $2j\ge n$,
\begin{equation}\label{eq:densez}
 \E_{\mu_j}\Bigl(\frac{Z}{z_j}-1\Bigr)^2\le CN^{-3},\qquad \log z_j=\log(\pmk p^n)+\E_{\mu_j}\Lambda_G+O(N^{-3}).
\end{equation}
\end{proposition}

The statement ``in particular'' follows, since $\sum_{j\ge h_0}j^{-3/2}=O(h_0^{-1/2})$ and $N\cdot N^{-2}\to0$. The rest of the section proves the two displays. We know from Section~\ref{sec:zerofree} that $Z(G)$ is close to $\pmk p^n\exp\Lambda_G$ when $G$ satisfies the norm bound, and from Proposition~\ref{prop:countvar} that $\Lambda_G$ is concentrated. What remains is to control the rare graphs. For dense degrees this is immediate, because they are extremely rare. For sparse degrees they could still carry a large part of $z_j$, and excluding this is the main point.

\subsection{Dense degrees: \texorpdfstring{$2j\ge n$}{2j >= n}}
For $j=d$ there is nothing to prove. Here $p$ is bounded below, so $|B_{uv}|\le C/N$; as every component of a multigraph in Lemma~\ref{lem:templates} has at least as many edges as vertices, $\Lambda_G$ is bounded on \emph{all} $j$-regular graphs. Put $\bar{\Lambda}_j=\E_j\Lambda_G$, $\Delta=\Lambda_G-\bar{\Lambda}_j$ and $\Upsilon=Z/(\pmk p^n\e^{\bar{\Lambda}_j})=W_G(1)\e^{-\bar{\Lambda}_j}$. Call $G$ good if $\|V\|_{\op}\le j^{2/3}/2$. For good $G$ we have $\|B\|_{\op}\le j^{-1/3}/2$, so Lemma~\ref{lem:zero} gives $\Upsilon=\exp(\Delta+O(N^{-4}))$, whence
\[
 |\Upsilon-1-\Delta|\le C(\Delta^2+N^{-4}),\qquad |\Upsilon-1|\le C(|\Delta|+N^{-4}).
\]
By Lemma~\ref{lem:hoeffding} a graph is not good with probability at most $\exp(-cN^{4/3})$, while $\Upsilon\le\e^{CN}$ always, since $Z\le\pmk$. So these graphs are negligible. As $\E_j\Delta=0$ and $\E_j\Delta^2\le CN^{-3}$ by Proposition~\ref{prop:countvar}, we get $\E_j\Upsilon=1+O(N^{-3})$ and $\E_j(\Upsilon-1)^2=O(N^{-3})$. Since $Z/z_j=\Upsilon/\E_j\Upsilon$, this proves \eqref{eq:densez}, and hence \eqref{eq:conc} for $2j\ge n$.

\subsection{Sparse degrees: reduction to an upper bound for \texorpdfstring{$z_j$}{z\_j}}
From now on $b\le j$ and $2j<n$, and $N$ is large. Define $\bar{\Lambda}_j$ as above and put $\alpha_j=z_j/(\pmk p^n\e^{\bar{\Lambda}_j})$ and $\zeta=Z/z_j$. Call $G$ good if it satisfies the norm bound \eqref{eq:norm}. Since $\E_j\zeta=1$ we have $\E_j|\zeta-1|=2\E_j(1-\zeta)^+$, and on good graphs $\log\zeta=(\Lambda_G-\bar{\Lambda}_j)-\log\alpha_j+O(N^{-4})$. Since $(1-\zeta)^+$ is at most $1$, and at most $(-\log\zeta)^+$,
\[
 \E_j|\zeta-1|\le 2\Bigl((\Var_{\mu_j}\Lambda_G)^{1/2}+\max(\log\alpha_j,0)+CN^{-4}+\mu_j(G\text{ not good})\Bigr).
\]
By Proposition~\ref{prop:countvar} and Lemma~\ref{lem:norm}, it remains to prove
\begin{equation}\label{eq:alpha}
 \log\alpha_j\le C\bigl(j^{-3/2}+N^{-2}\bigr).
\end{equation}

\subsection{The upper bound}
Jensen's inequality only gives a lower bound for $z_j$. For the other direction we show that the graphs on which $\log Z\approx\Lambda_G$ may fail carry a small part $\nu$ of $\E_jZ$; to see this, a graph counted $Z(G)$ times is viewed as a graph of degree $j-1$ plus a perfect matching.

Call $G$ \emph{exceptional} if $\|B_G\|_{\op}>2j^{-1/3}$ or $|\Lambda_G-\bar{\Lambda}_j|>1$, and let $\nu=\E_j[Z\ind_{\{G\text{ exceptional}\}}]/z_j$. On the other graphs, by Lemma~\ref{lem:zero} and since $\e^x\le1+x+x^2$ for $|x|\le1$, with $\Delta=\Lambda_G-\bar{\Lambda}_j$,
\[
 Z=\pmk p^nW_G(1)\le\pmk p^n\e^{\bar{\Lambda}_j+CN^{-4}}(1+\Delta+\Delta^2).
\]
The last factor is positive for every $\Delta$, so we may average over all graphs: $(1-\nu)z_j\le\pmk p^n\e^{\bar{\Lambda}_j+CN^{-4}}(1+\Var_{\mu_j}\Lambda_G)$. Hence, if $\nu\le\frac12$,
\[
 \log\alpha_j\le CN^{-4}+\Var_{\mu_j}\Lambda_G+2\nu .
\]
So it is enough to show that $\nu\le C(j^{-3/2}+N^{-2})$.

\emph{Seeing $G$ through a perfect matching it contains.} Weighting by $Z(G)$ amounts to adding a perfect matching to a graph of degree $j-1$; the latter is then weighted by the number of perfect matchings of its dense complement, which is concentrated. Precisely, $(G,M)\mapsto(G'=G\setminus M,M)$ is a bijection from the pairs ($G$ $j$-regular, $M$ a perfect matching of $G$) to the pairs ($G'$ $(j-1)$-regular, $M$ a perfect matching of the complement $\bar G'$). Let $r(G')$ be the proportion of perfect matchings $M$ of $\bar G'$ such that $G'\cup M$ is exceptional. The graph $\bar G'$ is uniform of degree $N-j>3n/2$, and there are as many $(j-1)$-regular as $(N-j)$-regular graphs. By the Cauchy--Schwarz inequality and since $0\le r\le1$,
\[
 \nu=\frac{\E_{j-1}[Z(\bar G')\,r(G')]}{\E_{j-1}Z(\bar G')}
 \le\Bigl(\frac{\E_{N-j}Z^2}{z_{N-j}^2}\Bigr)^{1/2}\bigl(\E_{j-1}r^2\bigr)^{1/2}
 \le\bigl(2\,\E_{j-1}r\bigr)^{1/2},
\]
using \eqref{eq:densez} at the degree $N-j$. It remains to show that $\E_{j-1}r\le C(N^{-4}+j^{-3})$.

\emph{When is $G'\cup M$ exceptional?} Write $G=G'\cup M$.

(i) \emph{Norm.} Let $p'=(j-1)/d$ and $Y'=Y_{G'}$, and let $\Pi$ be the adjacency matrix of $M$. Then $Y_G=(1-1/j)Y'-(\mathbf J-I)/j+\Pi/p$. Since $pN\ge j$ and $j\ge3$, if $\|Y'/N\|_{\op}\le(j-1)^{-1/3}$ then
\[
 \|Y_G/N\|_{\op}\le(1-1/j)(j-1)^{-1/3}+2/j\le 2j^{-1/3}.
\]
So the norm condition can fail only if $G'$ violates its own norm bound, which by Lemma~\ref{lem:norm} has probability $O(N^{-4})$.

(ii) \emph{The subgraph counts.} We have $\inj(F_i,G)=\inj(F_i,G')+\mathrm{new}_i(G',M)$, where $\mathrm{new}_i$ counts the embeddings of $F_i$ into $G$ which use an edge of $M$. Hence $\Lambda_G-\bar{\Lambda}_j=\Delta'(G')+\varsigma+\sum_{i\in\mathcal I}c_i\,\mathrm{new}_i$, where the $c_i$ are those of degree $j$,
\[
 \Delta'(G')=\sum_{i}c_i\bigl(\inj(F_i,G')-\E_{j-1}\inj(F_i,\cdot)\bigr),\qquad
 \varsigma=\sum_{i}c_i\bigl(\E_{j-1}-\E_j\bigr)\inj(F_i,\cdot).
\]
By Lemma~\ref{lem:incprob}, $\E_l\inj(F,\cdot)=(N)_v(l/d)^e(1+O(1/l))$ for a graph with $v$ vertices and $e$ edges, so the means for $l=j-1$ and $l=j$ differ by $O((N)_vp^e/j)$; with \eqref{eq:tpl} this gives $\varsigma=O(1/j)$. So $|\varsigma|\le\frac13$, and $|\Lambda_G-\bar{\Lambda}_j|>1$ forces $|\Delta'(G')|>\frac13$ or $|c_i|\,\mathrm{new}_i>1/(3|\mathcal I|)$ for some $i$.

(iii) Consequently, writing $\E_M$ for the mean over the perfect matchings of $\bar G'$,
\[
 r(G')\le\ind_{\{\|Y'/N\|_{\op}>(j-1)^{-1/3}\}}+9\Delta'(G')^2+\sum_i(3|\mathcal I|c_i)^4\,\E_M\,\mathrm{new}_i^4 .
\]
The coefficients $c_i$ of degree $j$ satisfy the hypothesis of Proposition~\ref{prop:countvar} at the degree $j-1$ too, so $\E_{j-1}{\Delta'}^2\le Cj^{-3}$. It remains to see that $c_i^4\,\E_{j-1}\E_M\mathrm{new}_i^4\le Cj^{-4}$, which follows from the next two lemmas.

The first says that a perfect matching of a very dense regular graph contains prescribed edges with probability at most a constant factor larger than in $K_N$.

\begin{lemma}\label{lem:matchprob}
Let $H$ be a $D$-regular graph on $[N]$, $D\ge 3N/4$, and $S$ a bounded set of edges, $N\ge16(|S|+1)$. A uniform perfect matching of $H$ contains $S$ with probability at most $(4/N)^{|S|}$.
\end{lemma}
\begin{proof}
It suffices to show $\PP(S\cup\{uv\}\subset M)\le(4/N)\,\PP(S\subset M)$ for $uv\notin S$. Let $S\cup\{uv\}\subset M$. Choose an edge $xy$ of $M$, with an orientation, away from the ends of $S\cup\{uv\}$ and with $ux,vy\in H$; there are at least $2D-N-4|S|-4\ge N/4$ choices. Replace $uv,xy$ by $ux,vy$. The new matching contains $S$, and it determines the old one, since $x,y$ are the partners of $u,v$.
\end{proof}

\begin{lemma}\label{lem:new}
Let $F$ be a simple graph as in Proposition~\ref{prop:countvar} and $2j<n$. Then $\E_{j-1}\E_M\,\mathrm{new}^4\le Cj^{4(e-1)}N^{4(\chi-1)}$.
\end{lemma}
\begin{proof}
First, for a bounded set $R$ of edges of $K_N$,
\begin{equation}\label{eq:weightsum}
 \sum_{\varphi}N^{-|\varphi F\setminus R|}\le CN^{\chi-1},
\end{equation}
the sum over injective maps $\varphi\colon V(F)\to[N]$. Let $U$ be the set of vertices of $F$ which $\varphi$ sends outside the ends of $R$. For a given $U$ there are $O(N^{|U|})$ maps, and $\varphi F\setminus R$ contains the images of all edges of $F$ meeting $U$. There are at least $|U|+1-\chi$ of these: if $U$ is everything this is $e\ge v+1-\chi$; otherwise at most $\chi-1$ components lie inside $U$, and a component $\mathcal C$ has at least $|\mathcal C\cap U|$ edges meeting $U$ if it leaves $U$, and at least $|\mathcal C|-1$ if not.

Now expand $\mathrm{new}^4$ over four embeddings $\varphi_1,\dots,\varphi_4$, and let $F^{\cup}=\bigcup_t\varphi_tF$. For a nonzero term, $S=F^{\cup}\cap M$ meets every $\varphi_tF$, and $F^{\cup}\setminus S\subset G'$. There are boundedly many possible sets $S$, and by Lemmas~\ref{lem:matchprob} and~\ref{lem:crude} (the degree of $\bar G'$ is $N-j\ge 3N/4$),
\[
 \E\,\ind_{\{S\subset M,\ F^{\cup}\setminus S\subset G'\}}\le C N^{-|S|}(j/N)^{|F^{\cup}|-|S|}=Cj^{|F^{\cup}\setminus S|}N^{-|F^{\cup}|}.
\]
Here $|F^{\cup}\setminus S|\le 4(e-1)$. Finally $\sum_{\varphi_1,\dots,\varphi_4}N^{-|F^{\cup}|}\le CN^{4(\chi-1)}$, by applying \eqref{eq:weightsum} to one embedding after the other, with $R$ the union of the previous images.
\end{proof}

With $|c|\le CN^{1-\chi}j^{-e}$, Lemma~\ref{lem:new} gives $c^4\,\E\,\mathrm{new}^4\le Cj^{-4}$. This proves $\E_{j-1}r\le C(N^{-4}+j^{-3})$, hence \eqref{eq:alpha} and Proposition~\ref{prop:conc}.\qed

\section{Coupling of degrees and typical paths}\label{sec:paths}

For $1\le i\le d$ let $\delta_i=\frac12\E_{\mu_i}|Z/z_i-1|$. It is the total variation distance between $\mu_i$ and its size-biased version with density $Z/z_i$, and $2\delta_i\le(\E_{\mu_i}(Z/z_i-1)^2)^{1/2}$. By Proposition~\ref{prop:conc}, $\sum_{i\ge b}\delta_i\to0$. This is what allows one to run through the degrees one perfect matching at a time. Couplings of random regular graphs of consecutive degrees by perfect matchings are studied in \cite{Gao}.

The idea is that a random perfect matching removed from a $(j+1)$-regular graph, chosen with probability proportional to its number of perfect matchings, leaves a $j$-regular graph whose law is uniform up to a second bias of the same kind.

\begin{lemma}\label{lem:coupling}
Let $1\le k_0<k_1<d$. There are random graphs $H_j$ $(k_0\le j\le k_1)$, each with law exactly $\mu_j$, on the same probability space as a random construction $G_{k_1},G_{k_1-1},\dots,G_{k_0}$ started from $G_{k_1}=H_{k_1}$ (at each step a uniform perfect matching of $G_{j+1}$ is removed; if there is none the construction stops, which we count as $G_i\ne H_i$ for all $i\le j$), such that
\[
 \PP(H_j\ne G_j\text{ for some }j)\le\sum_{j=k_0}^{k_1-1}(\delta_{j+1}+\delta_{d-j}).
\]
\end{lemma}
\begin{proof}
Given $H_{j+1}\sim\mu_{j+1}$, couple it optimally with a graph $H^*$ of law $\mu_{j+1}$ biased by $Z$: they differ with probability $\delta_{j+1}$. Remove from $H^*$ a uniform perfect matching. A pair (graph of degree $j+1$, matching in it) chosen uniformly is the same as a pair (graph $K$ of degree $j$, matching in its complement) chosen uniformly; hence the law of $K=H^*-M$ is $\mu_j$ biased by the number of perfect matchings of the complement. Since the complement of a $\mu_j$-distributed graph has law $\mu_{d-j}$, the distance from this law to $\mu_j$ is $\delta_{d-j}$. Couple $K$ optimally with $H_j\sim\mu_j$. For the construction, remove the same matching $M$ if $G_{j+1}=H^*$, and otherwise an independent uniform perfect matching of $G_{j+1}$; in both cases the matching removed is uniform given $G_{j+1}$. If $G_{j+1}=H_{j+1}=H^*$ then $G_j=K$, which equals $H_j$ unless the second coupling fails. A union bound finishes the proof.
\end{proof}

\subsection{Typical behaviour of the random construction}
Let $\Qlaw$ be the law of the construction started at $G_d=K_N$: given $G_j$, choose a uniform perfect matching of it and remove it to get $G_{j-1}$; if there is none, record failure.

\begin{proposition}\label{prop:typical}
Under $\Qlaw$ the construction reaches $G_b$ with probability $1-o(1)$, and, in probability,
\[
 \sum_{j>b}\Bigl|\frac{Z(G_j)}{z_j}-1\Bigr|\longrightarrow0,\qquad f_b(G_b)\longrightarrow1 .
\]
Moreover the law of $G_b$ is within $o(1)$ of $\mu_b$ in total variation.
\end{proposition}
\begin{proof}
\emph{The first $b$ steps.} Here $\jc=d-j<b$. By Lemma~\ref{lem:nearcomplete}, $|Z(G_j)/z_j-1|=O(\jc^{\,2}/N)$ whatever the graph, so these steps never fail for large $N$ and contribute $O(b^3/N)=o(1)$ to the sum.

\emph{The graph after $b$ steps.} Let $G^{(1)}$ be the union of the first $b$ matchings, so $G_{d-b}$ is its complement. By Remark~\ref{rem:uniformtuple}, the law of the first $b$ matchings is within $o(1)$ of the uniform law on ordered $b$-tuples of disjoint matchings, and under the latter $G^{(1)}$ has density $\Col(H)/\E_{\mu_b}\Col=f_b(H)/\E_{\mu_b}f_b$ with respect to $\mu_b$. By Proposition~\ref{prop:block} this density tends to $1$ in $L^1$. So $G_{d-b}$ is within $o(1)$ of $\mu_{d-b}$.

\emph{The middle.} Apply Lemma~\ref{lem:coupling} with $k_1=d-b$ and $k_0=b$, coupling $H_{d-b}$ with $G_{d-b}$ at the start. All indices $j+1$ and $d-j$ are at least $b$, so with probability $1-o(1)$ we have $G_j=H_j$ for $b\le j\le d-b$. Since each $H_j$ has law $\mu_j$,
\[
 \E\sum_{b<j\le d-b}\Bigl|\frac{Z(H_j)}{z_j}-1\Bigr|=\sum_{b<j\le d-b}2\delta_j\to0 .
\]
Finally $G_b=H_b\sim\mu_b$ with high probability, and $f_b\to1$ in $L^2(\mu_b)$ by Proposition~\ref{prop:block}.
\end{proof}

\subsection{Two early blocks}
Let $G^{(1)}$ and $G^{(2)}$ be the unions of the first $b$ and of the next $b$ matchings. Note that $2b\le d-b$.

\begin{lemma}\label{lem:pack}
Let $H,H'$ be any two $b$-regular graphs on $[N]$ and $\sigma$ a uniform permutation of $[N]$. Then, uniformly in $H,H'$,
\[
 \PP\bigl(\sigma(H')\text{ and }H\text{ have no common edge}\bigr)=(1+o(1))\,\e^{-b^2/2}.
\]
\end{lemma}
\begin{proof}
Exclude one at a time the events ``$\sigma$ maps the edge $e'$ of $H'$ to the edge $e$ of $H$''; there are $(Nb/2)^2$ of them. We show that, given the previous exclusions, each has probability $\frac{2}{N(N-1)}(1+O(b^2/N))$; this gives $\exp(-b^2/2+O(b^4/N))$. Let $\mathcal A$ be the set of permutations satisfying the previous exclusions.

\emph{Upper bound.} For $\sigma$ uniform in $\mathcal A$, conditioned on a bounded number of values, the probability of one further value $\sigma(x)=a$ is at most $(N-O(b^2+1))^{-1}$. Indeed, given $\sigma\in\mathcal A$ with $\sigma(x)=a$, exchange the images of $x$ and of another free vertex $z$. The new permutation lies in $\mathcal A$ unless an edge of $H'$ at $x$ or at $z$ now lands on a forbidden place: this excludes $O(b^2)$ values of $z$, and we also omit the neighbours of $x$. The original $\sigma$ can be recovered. Applying this twice and counting the two orientations gives the upper bound.

\emph{Lower bound.} Let $e'=xy$, $e=ac$, and take $\sigma$ uniform in $\mathcal A$, with $u=\sigma^{-1}(a)$, $v=\sigma^{-1}(c)$. Define $\sigma'$ by $x\mapsto a$, $y\mapsto c$, $u\mapsto\sigma(x)$, $v\mapsto\sigma(y)$, and $\sigma'=\sigma$ elsewhere. We show $\sigma'\in\mathcal A$ with probability $1-O(b^2/N)$; since $\sigma$ is determined by $\sigma'$ and $(u,v)$, this gives at least $(1-O(b^2/N))|\mathcal A|/N^2$ elements of $\mathcal A$ with $x\mapsto a$, $y\mapsto c$, and hence the claim. By the upper bound (also applied to $\sigma^{-1}$), with probability $1-O(b/N)$ the vertices $x,y,u,v$ are distinct and span no edge of $H'$ other than $xy$; the edge $xy$ goes to $ac$, which is not yet excluded. For a neighbour $z$ of $x$ or $y$ outside these four vertices, $\sigma(z)$ must avoid the neighbours of $a$, resp.\ $c$, in $H$: this fails with probability $O(b^2/N)$. For neighbours of $u,v$, condition first on $u$, $v$, $\sigma(x)$ and $\sigma(y)$ and apply the same bound.
\end{proof}

\begin{proposition}\label{prop:two}
$\E_{\Qlaw}f_b(G^{(1)})f_b(G^{(2)})=1+o(1)$.
\end{proposition}
\begin{proof}
Here $f_b(H)$ is understood for the $b$-regular graphs $G^{(1)},G^{(2)}$. Under $\Qlaw$ all ordered $2b$-tuples of disjoint matchings have asymptotically the same probability (Remark~\ref{rem:uniformtuple}). Two independent uniform ordered $b$-tuples, conditioned to be disjoint from each other, form a uniform such $2b$-tuple. The law of each tuple is invariant under relabelling and so is $f_b$; hence, by Lemma~\ref{lem:pack}, the conditioning changes the expectation of $f_b(G^{(1)})f_b(G^{(2)})$ by a factor $1+o(1)$ only, and without the conditioning the expectation is the square of $\E f_b(G^{(1)})$. For a uniform tuple, $\E f_b(G^{(1)})=\E_{\mu_b}f_b^2/\E_{\mu_b}f_b=1+o(1)$ by Proposition~\ref{prop:block}.
\end{proof}

\section{Comparison of logarithms}\label{sec:comparison}

The concentration under $\mu_j$ says nothing about the graph formed by $j$ colours of a \emph{given} schedule. This section compares the two on average, at the level of logarithms. Fix an ordered one-factorization $\Fac$ of $K_N$, and let, as before, $\Fac_j$ be the union of a uniformly random set of $j$ of its $d$ colours. A \emph{cyclic word} $w$ is a sequence of letters $w_1,\dots,w_m$, $m\ge3$, in which cyclically consecutive letters are distinct. Assign to the distinct letters of $w$ distinct colours, and count the sequences of distinct vertices $v_1,\dots,v_m$ such that $v_iv_{i+1}$ (indices mod $m$) has the colour of $w_i$. Let $X_w(\Fac)$ be the average of this count over all assignments of colours. For example, for $w=abab$ one counts the $4$-cycles whose edges alternate between two colours, and averages over the ordered pairs of distinct colours.

\begin{proposition}\label{prop:comp}
There are a finite set $\mathcal W$ of cyclic words in which every letter occurs at least twice, and a constant $C$, such that uniformly in $\Fac$,
\begin{equation}\label{eq:comp}
 \sum_{j>b}\bigl(\E\log Z(\Fac_j)-\log z_j\bigr)\le o(1)+\frac Cb\sum_{w\in\mathcal W}X_w(\Fac).
\end{equation}
\end{proposition}

The proof replaces both logarithms by the same polynomial in small subgraph counts and compares the counts term by term.

\subsection{Proof of Proposition~\ref{prop:comp}}
\emph{Passing to polynomials.} Recall $\Lambda_H=\sum_{i=1}^{L}[t^i]\log W_H(t)$. By Lemma~\ref{lem:templates} and since $|B_{uv}|\le1$, $\Lambda_H$ is bounded by a fixed power of $N$. For a graph satisfying \eqref{eq:norm}, Lemma~\ref{lem:zero} gives $\log(Z(H)/(\pmk p^n))=\Lambda_H+O(N^{-4})$.

For $G$ of law $\mu_j$ we need a \emph{lower} bound for $\log z_j$. Let $\mathcal G$ be the event \eqref{eq:norm}. By Jensen's inequality and since $Z\ge0$,
\[
 \E[\log(Z/(\pmk p^n))\mid\mathcal G]\le\log\E[Z/(\pmk p^n)\mid\mathcal G]\le\log\frac{z_j}{\pmk p^n}-\log\PP(\mathcal G).
\]
With Lemma~\ref{lem:norm} this gives $\log(z_j/(\pmk p^n))\ge\E_{\mu_j}\Lambda_G-O(N^{-4})$. For $\Fac_j$, which always has a perfect matching, $|\log(Z(\Fac_j)/(\pmk p^n))|=O(N\log N)$ off $\mathcal G$. Hence
\[
 \E\log Z(\Fac_j)-\log z_j\le\E\,\Lambda_{\Fac_j}-\E_{\mu_j}\Lambda_G+O(N^{-4}),
\]
and it remains to compare the two polynomial averages.

\emph{Reduction to injective counts.} By Lemma~\ref{lem:shape} applied with the same degree $j$,
\[
 \E\,\Lambda_{\Fac_j}-\E_{\mu_j}\Lambda_G=\sum_{i\in\mathcal I}c_i\bigl(\E\inj(F_i,\Fac_j)-\E_{\mu_j}\inj(F_i,G)\bigr).
\]
Since each $F_i$ has a cycle, $v+1\le e+\chi$ in \eqref{eq:tpl}, and consequently $c_i(N)_vp^e$ is bounded.

\emph{The colour computation.} Fix one of the $F_i$, call it $F$ and its coefficient $c$. For an embedding $\varphi$ of $F$ into $K_N$ let $\varpi$ be the partition of the edges of $F$ by equality of colour in $\Fac$, $\sigma$ its number of classes and $m_2$ the number of pairs of edges of equal colour; let $K_\varpi$ count the embeddings with pattern $\varpi$. Then $\PP(\varphi(F)\subset \Fac_j)=\theta_\sigma$, where $\theta_i=(j)_i/(d)_i$. For a uniformly random embedding, each of the $\iota_0=\binom e2-\iota$ pairs of non-adjacent edges has equal colours with probability $1/(N-3)$, and adjacent edges never do. In the following decomposition the first two terms are those which reproduce the inclusion probabilities of Lemma~\ref{lem:incprob}; the bracket is what repeated colours add. Writing
\[
 \theta_\sigma=\theta_e+m_2(\theta_{e-1}-\theta_e)+\bigl[\theta_\sigma-\theta_e-m_2(\theta_{e-1}-\theta_e)\bigr],
\]
and noting that the bracket vanishes when $e-\sigma\le1$, we get
\[
 \E\inj(F,\Fac_j)=(N)_v\Bigl[\theta_e+\frac{\iota_0}{N-3}(\theta_{e-1}-\theta_e)\Bigr]+\sum_{\varpi:\,e-\sigma\ge2}\bigl[\theta_\sigma-\theta_e-m_2(\theta_{e-1}-\theta_e)\bigr]K_\varpi .
\]
The first part, divided by $(N)_vp^e$, equals $1-\iota(1/j-1/d)+O(j^{-2})$: indeed $\theta_e/p^e=1-\binom e2(1/j-1/d)+O(j^{-2})$ and $(\theta_{e-1}-\theta_e)/p^e=(d/j-1)(1+O(1/j))$. By Lemma~\ref{lem:incprob} it therefore differs from $\E_{\mu_j}\inj(F,G)/((N)_vp^e)$ by $O(j^{-2})$. Multiplied by the bounded quantity $c(N)_vp^e$, these differences add up to $O(1/b)=o(1)$ over $j>b$.

\emph{Repeated colours.} Choose a cycle of $F$ and let $w$ be its colour word under $\varpi$. Given the colours, the image of this cycle is one of the cycles counted by $X_w$, its first vertex determines it, the rest of its component is then determined, and every other component has at most $N$ positions. Hence $K_\varpi\le(d)_\sigma N^{\chi-1}X_w(\Fac)$. The bracket is $O(\theta_\sigma)$, and $(d)_\sigma\theta_\sigma=(j)_\sigma$. With \eqref{eq:tpl}, the contribution to $c\,\E\inj(F,\Fac_j)$ is at most
\[
 C\,N^{1-\chi}j^{-e}(j)_\sigma N^{\chi-1}X_w\le Cj^{\sigma-e}X_w\le Cj^{-2}X_w,
\]
since $\sigma\le e-2$. The sum over $j>b$ is at most $CX_w/b$. Finally, if some letter occurs only once in $w$, then the first vertex and the other colours determine its two ends and hence its colour, so that $X_w\le N/(d-|w|)=O(1)$, where $|w|$ is the length of $w$, and the term is $O(1/b)$. The remaining words form a finite set.\qed

\section{Entropy and proof of the theorems}\label{sec:entropy}

Let $\U$ be the uniform law on ordered one-factorizations of $K_N$ (they exist, by the classical round-robin construction) and $\Qlaw$ the law of the random construction.

The estimates are now combined: the lower bound uses concentration, the upper bound compares the uniform schedule with the random construction through their relative entropy.

\subsection{The lower bound}
Each successful sequence of the first $d-b$ matchings has $\Qlaw$-probability $\prod_{j>b}Z(G_j)^{-1}$ and can be completed in $\Col(G_b)=P_bf_b(G_b)$ ways. Since $P_d=P_b\prod_{j>b}z_j$,
\begin{equation}\label{eq:identity}
 \frac{\Col(K_N)}{P_d}=\E_{\Qlaw}\Bigl[f_b(G_b)\prod_{j>b}\frac{Z(G_j)}{z_j}\Bigr],
\end{equation}
failed sequences contributing $0$. The integrand is nonnegative and tends to $1$ in probability by Proposition~\ref{prop:typical}. Hence
\begin{equation}\label{eq:lower}
 \Col(K_N)\ge(1-o(1))\,P_d .
\end{equation}

\subsection{The upper bound}
Let $\Ent$ be the relative entropy of the law of the first $d-b$ matchings under $\U$ with respect to their law under $\Qlaw$. It is finite, since every initial part of a one-factorization has positive $\Qlaw$-probability. Under $\U$ this initial part has probability $\Col(G_b)/\Col(K_N)$, so the ratio of the two probabilities is $\Col(G_b)\prod_{j>b}Z(G_j)/\Col(K_N)$ and
\begin{equation}\label{eq:kl}
 \Ent+\log\frac{\Col(K_N)}{P_d}=\E_{\U}\log f_b(G_b)+\sum_{j>b}\E_{\U}\log\frac{Z(G_j)}{z_j}.
\end{equation}
We use the variational inequality: for a nonnegative function $g$ of the initial part,
\begin{equation}\label{eq:dv}
 \E_{\U}\log g\le\Ent+\log\E_{\Qlaw}g,
\end{equation}
which follows from Jensen's inequality applied to $\log\E_{\U}[g\,\dif\Qlaw/\dif\U]$.

\emph{The last block.} Under $\U$ the colours are exchangeable: the last block $G_b$ has the same law as $G^{(1)}$ and as $G^{(2)}$. Both are determined by the initial part since $2b\le d-b$. Apply \eqref{eq:dv} to $g=f_b(G^{(1)})f_b(G^{(2)})$, which is positive under $\U$, and Proposition~\ref{prop:two}:
\[
 2\,\E_{\U}\log f_b(G_b)=\E_{\U}\log g\le\Ent+o(1).
\]

\emph{The other terms.} By exchangeability again, under $\U$ the graph $G_j$ has the law of $\Fac_j$ built from a uniformly random one-factorization $\Fac$. Averaging Proposition~\ref{prop:comp} over $\Fac$ gives
\[
 \sum_{j>b}\E_{\U}\log\frac{Z(G_j)}{z_j}\le o(1)+\frac Cb\sum_{w\in\mathcal W}\E_{\U}X_w(\Fac).
\]

\emph{Short cycles.} We show that $\E_{\U}X_w\le\Ent+O_w(1)$. Let $m$ be the length of $w$. By exchangeability $\E_{\U}X_w=\E_{\U}Y$, where $Y$ counts the cycles with colour word $w$ when the letters are given fixed names among the first colours. So $Y$ is a function of a bounded number of initial matchings and, by \eqref{eq:dv} with $g=\e^{Y}$, it suffices that $\E_{\Qlaw}\e^{Y}=O(1)$. Under $\Qlaw$ these initial matchings have a density bounded with respect to independent uniform matchings, by \eqref{eq:avoid}; so we may take them independent. As a vertex in a given position determines the whole cycle, each counted cycle meets at most $m^2$ others; hence if $Y\ge m^2\sigma$, there are $\sigma$ vertex-disjoint counted cycles. The expected number of sets of $\sigma$ such cycles is at most
\[
 \frac{N^{m\sigma}}{\sigma!}\Bigl(\frac{\e}{N}\Bigr)^{m\sigma},
\]
because $k$ prescribed disjoint edges lie in a uniform matching with probability $1/((N-1)(N-3)\cdots(N-2k+1))\le(\e/N)^k$. So $\PP(Y\ge m^2\sigma)\le\e^{m\sigma}/\sigma!$, and $\E\e^{Y}$ is bounded.

\subsection{Proof that \texorpdfstring{$\Col(K_N)\sim P_d$}{Col(K\_N) \textasciitilde\ P\_d}}
Combining \eqref{eq:kl} with the three bounds,
\[
 \Ent+\log\frac{\Col(K_N)}{P_d}\le\frac{\Ent}2+O\Bigl(\frac{\Ent}b\Bigr)+o(1).
\]
By \eqref{eq:lower} the logarithm is at least $-o(1)$. Hence $\Ent=o(1)$, and then $\log(\Col(K_N)/P_d)\le o(1)$. So
\begin{equation}\label{eq:pd}
 \Col(K_N)\sim P_d .
\end{equation}

\subsection{Proof of Theorem~\ref{thm:tv}}
\emph{The case $h\ge b$.} Since $\Ent=o(1)$, Pinsker's inequality shows that the total variation distance between the laws of the first $d-b$ matchings under $\U$ and under $\Qlaw$ is $o(1)$; the first $d-h$ matchings are among them.

\emph{The case $h<b$, $h\to\infty$.} Only here, and in the corresponding range of Corollary~\ref{cor:union}, is Gao's theorem needed. Given the first $d-b$ matchings, $\U$ continues with a uniform one-factorization of $G_b$, while $\Qlaw$ continues the construction. The first $d-b$ matchings are asymptotically equal in law and, under $\Qlaw$, $G_b$ is close to $\mu_b$ (Proposition~\ref{prop:typical}). So it suffices to show that for $G_b$ of law $\mu_b$ the two continuations down to degree $h$ are asymptotically equal in law. On a successful path with $\Col(G_b)>0$, the ratio of the probability given by the uniform factorization to that given by the construction is
\[
 \frac{\Col(G_h)}{\Col(G_b)}\prod_{j=h+1}^{b}Z(G_j)=\frac{f_h(G_h)}{f_b(G_b)}\prod_{j=h+1}^{b}\frac{Z(G_j)}{z_j},
\]
and it is enough that this tend to $1$ in probability under the construction. We need the concentration of $Z$ for small degrees. By Gao's theorem \cite[Theorem~10 of the arXiv version]{Gao}, for $3\le j\le b$,
\[
 \E_{\mu_j}Z^2=\Bigl(1+\frac1{6j^3}+O\Bigl(j^{-4}+\frac{j^3}{N}+\sqrt{j/N}\,\log^3N\Bigr)\Bigr)(\E_{\mu_j}Z)^2,
\]
which is valid for $j=o(N^{1/3})$; since $2\delta_j\le(\E_{\mu_j}(Z/z_j-1)^2)^{1/2}$ and $j\le b$, it gives $\delta_j=O(j^{-3/2})$ there. Together with Proposition~\ref{prop:conc} this gives $\sum_{j>h}\delta_j\to0$, and Lemma~\ref{lem:coupling}, with $k_1=b$ and $k_0=h$, couples $G_j$ $(h\le j\le b)$ with graphs $H_j$ of law $\mu_j$ so that they agree with probability $1-o(1)$. It follows as in Proposition~\ref{prop:typical} that $\prod_{h<j\le b}Z(G_j)/z_j\to1$, while $f_b(G_b)\to1$ and $f_h(G_h)\to1$ by Proposition~\ref{prop:block}. This proves Theorem~\ref{thm:tv}.\qed

\subsection{Proof of Corollary~\ref{cor:union}}
By exchangeability the graph formed by $j$ rounds of a uniform schedule has the law under $\U$ of $G_j$, the union of the last $j$ matchings. It depends only on the first $d-j$ matchings, so by Theorem~\ref{thm:tv} with $h=j$ its law is within $o(1)$ in total variation of the law of $G_j$ under $\Qlaw$. It remains to compare the latter with $\mu_j$; we may treat three ranges separately.

If $b\le j\le d-b$, the proof of Proposition~\ref{prop:typical} shows that $G_j=H_j$ with probability $1-o(1)$, where $H_j$ has law $\mu_j$. If $j<b$, the coupling used for Theorem~\ref{thm:tv} (with $h=j\to\infty$; this uses Gao's theorem), started from $G_b$, whose law is close to $\mu_b$, shows that the law of $G_j$ is within $o(1)$ of $\mu_j$. If $j>d-b$ we do not need Gao's theorem, since Theorem~\ref{thm:tv} was used with $h=j\ge b$. In this case $G_j$ is the complement of the union of the first $k=d-j$ matchings, where $k<b$ and $k\to\infty$. By Remark~\ref{rem:uniformtuple} the law of this union is within $o(1)$ of the law with density $f_k/\E_{\mu_k}f_k$ with respect to $\mu_k$, hence within $o(1)$ of $\mu_k$ by Proposition~\ref{prop:block}. Taking complements gives the claim.\qed

\section{Evaluation of the product}\label{sec:evaluation}

It remains to compute $P_d$. By complementation it is enough to know $z_j$ for $j\ge n$, and there Proposition~\ref{prop:conc} reduces $\log z_j$ to the expectation of $\Lambda_G$, which involves a few small sums.

\begin{lemma}\label{lem:dense}
For $n\le j\le d$ put $p=j/d$ and $\kappa_j=d/j-1=(1-p)/p$, written $\kappa$ when $j$ is fixed. Uniformly,
\begin{equation}\label{eq:dense}
 \log z_j=\log(\pmk p^n)+\frac \kappa4+\frac{5\kappa+\kappa^2}{12N}+o(N^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
Since $j\ge n$, \eqref{eq:densez} gives $\log z_j=\log(\pmk p^n)+\E_{\mu_j}\Lambda_G+O(N^{-3})$, so only $\E_{\mu_j}\Lambda_G$ has to be computed. Expectations below are under $\mu_j$.

\emph{The coefficients.} Let $\ell_k=[z^k]\log R_B(z)$. We claim that, coefficient by coefficient up to the order $L$,
\begin{equation}\label{eq:rookco}
 \sum_{k\le L}z^k\,\E\ell_k=\frac{\kappa z^2}4+\frac1N\Bigl(-\frac{\kappa z^2}4+\frac{\kappa(\kappa-1)z^3}{3}-\frac{\kappa^2z^4}{2}\Bigr)+o(1/N).
\end{equation}
Recall from the proof of Lemma~\ref{lem:templates} that $\ell_k$ is a sum over connected quotient multigraphs with $k$ edges. The partitions into pairs give cycles; counting them, their total is $(-1)^k\tr B^k/(2k)$. For $k=2$, exactly $\tr B^2=(1-1/N)\kappa$. For $k\ge3$ the sum over distinct vertices of a cycle has expectation $o(1/N)$: by \eqref{eq:incprob}, after removing the factor $p^e$, the terms of first order involve at most two edges, and the centring $A/p-1$ annihilates them; the error term of \eqref{eq:incprob} is $O(N^{-2})$ here.

Every other term has at most $k-1$ distinct vertex labels, and only those with exactly $k-1$ labels matter at order $1/N$. To leading order the edge variables are then independent by \eqref{eq:incprob}, so every edge must occur at least twice (a single edge costs a further factor $1/N$, as for a triangle with one doubled edge). Connectedness on $k-1$ vertices requires $k-2$ distinct edges, so $k\le4$. For $k=3$ we have the triple edge: there are $4$ partitions giving it, with multiplier $4$, so its contribution is
\[
 \frac{4\cdot4}{2^3\,3!}\sum_{x,y}B_{xy}^3=\frac13\sum_{x,y}B_{xy}^3=\frac{\kappa(\kappa-1)}{3N}+O(N^{-2}).
\]
For $k=4$ we have a path of two doubled edges. It arises from the $4$-cycle by identifying one of the two pairs of opposite vertices, which contributes $2\cdot\frac18\cdot\frac{\kappa^2}{N}=\frac{\kappa^2}{4N}$, and from partitions into blocks of sizes $4,2,2$, of which there are $3\cdot2^4$, with multiplier $-6$, contributing
\[
 -\frac34\sum_x\Bigl(\sum_yB_{xy}^2\Bigr)^2=-\frac{3\kappa^2}{4N}+O(N^{-2}).
\]
This proves \eqref{eq:rookco}.

\emph{Passing to perfect matchings.} By \eqref{eq:gamma}, $W(t)=\E_X\exp\ell(t/X)$ with $\ell(z)=\sum_k\ell_kz^k$. Since $\E X^{-m}=1+m^2/N+O(N^{-2})$, coefficientwise $\E f(t/X)=f(t)+N^{-1}(t\partial_t)^2f(t)+O(N^{-2})$. Taking the logarithm,
\[
 \log W(t)=\ell(t)+N^{-1}\bigl\{(t\partial_t)^2\ell(t)+(t\partial_t\ell(t))^2\bigr\}+O(N^{-2}).
\]
The $\ell_k$ are bounded, $\ell_2$ is deterministic, and $\ell_k\to0$ in mean square for $k\ge3$: apply \eqref{eq:incprob} to two copies of a cycle, noting that copies sharing a vertex are a proportion $O(1/N)$. So the expectation of the braces is $\kappa t^2+\kappa^2t^4/4+o(1)$, coefficient by coefficient. Adding this to \eqref{eq:rookco}, with $z=t$, and putting $t=1$ gives $\E\Lambda_G=\frac \kappa4+\frac{5\kappa+\kappa^2}{12N}+o(1/N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:pd} it is enough to evaluate $P_d$. From \eqref{eq:inc} with $j=n-1$, $\mathcal N_{n-1}P_{n-1}=\prod_{i=n+1}^{d}z_i$, and $\mathcal N_{n-1}=\mathcal N_n$ by complementation. Hence
\[
 P_d=\frac{z_n}{\mathcal N_n}\prod_{j=n+1}^{d}z_j^{2}.
\]
The number $\mathcal N_n$ of graphs of degree $n$ on $2n$ vertices is given by the enumeration of dense regular graphs \cite{MWdense}, \cite[Corollary~1.5]{LW}; a proof of the case needed here is given in Appendix~\ref{app:enum} (Proposition~\ref{prop:middle}). With $p_n=n/d$,
\[
 \mathcal N_n\sim\sqrt2\,\e^{1/4}\bigl(p_n^{p_n}(1-p_n)^{1-p_n}\bigr)^{nd}\binom{d}{n}^{N}.
\]
Put $\mathcal D_n=(d!^{\,2}/d^{d})^{n}$. The product in which each $z_j$ is replaced by $\pmk(j/d)^n$ contains $\pmk^{d}$, and after division by $\mathcal N_n$ a direct simplification gives
\[
 \sim\frac{\pmk^{d}\,n!^{\,2n}}{\sqrt2\,\e^{1/4}\,n^{n(n+1)}(n-1)^{n(n-1)}},
\]
whose logarithm is $\log\mathcal D_n+d/2-\log2+o(1)$ by Stirling's formula. The first correction in \eqref{eq:dense} contributes, with $\kappa_j=d/j-1$ and $\sum_{j=n}^{2n-1}1/j=\log2+1/(4n)+O(n^{-2})$,
\[
 \frac14\Bigl(2\sum_{j=n}^{d}\kappa_j-\kappa_n\Bigr)=\frac d2\log2-\frac n2+o(1).
\]
The second is a Riemann sum:
\[
 \frac{1}{12N}\Bigl(2\sum_{j=n}^d(5\kappa_j+\kappa_j^2)-(5\kappa_n+\kappa_n^2)\Bigr)\to\frac16\int_{1/2}^{1}\Bigl(\frac1{x^2}+\frac3x-4\Bigr)\dif x=\frac12\log2-\frac16 .
\]
The errors $o(1/N)$ add up to $o(1)$. Altogether
\[
 \log P_d=\log\mathcal D_n+(n-1)\log2+\frac n2-\frac23+o(1),
\]
which is \eqref{eq:main}.
\end{proof}

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main} has been proved in Lean~4 (version \leanversion) with the library Mathlib (same version), in both of its forms: for numbered matchings and for unnumbered ones. The formal theorems have no hypothesis: apart from Mathlib, everything which they use is proved in the development.

The development is available at
\begin{center}
\leanrepository.
\end{center}
The file to read is \leanfilestatement. It imports only Mathlib and contains the following.
{\sloppy
\begin{itemize}
\item The numbers \leannumordered{} and \leannumunordered{} of one-factorizations of $K_{2n}$, with numbered and unnumbered matchings.
\item The statements to be proved:\\ \leanordered{} and\\ \leanunordered.\\ Their proofs are left open in this file, and are given under the same names in \leanfilesolution.
\end{itemize}
\par}
{\sloppy The final theorem of the proof is \leantheorem{} (file \leanfilefinal). It uses the two cases of the enumeration of regular graphs of Appendix~\ref{app:enum}, both known before (McKay and Wormald \cite{MW,MWdense}; Liebenau and Wormald \cite{LW}):
\begin{itemize}
\raggedright
\item the asymptotic number of graphs of degree $n$ on $2n$ vertices, in the folder \leanfoldermiddle{} (theorem\\ \leanmiddle);
\item the upper bound for degrees $k\le 2\lfloor(2n)^{1/200}\rfloor$, in the folder \leanfoldersparse{} (theorem\\ \leansparse).
\end{itemize}
The general theorems of these authors are not formalised here.\par}

{\sloppy The script \leanfilecheck{} builds the project and checks that the statements depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In addition, the \leanmodules{} modules of the proof have been rechecked by the kernel, one at a time, with the program \texttt{leanchecker}, Mathlib being taken as compiled. As a check of the definitions, Lean also proves that $K_4$ has $1$ and $K_6$ has $6$ one-factorizations with unnumbered matchings.\par}

The formal proof follows the general architecture of this paper, but not every argument. For instance, the zero-free disc is obtained there without the forest formula, the lower bound without the coupling of Lemma~\ref{lem:coupling}, and several error terms are weaker than the ones stated here (for example in Lemma~\ref{lem:incprob} and in \eqref{eq:densez}), which is sufficient for Theorem~\ref{thm:main}. The following have \emph{not} been formally verified: Theorem~\ref{thm:tv}; Corollary~\ref{cor:union}; the sharper error terms of this text; and the theorem of Gao. Apart from Mathlib, the development imports no third-party code.

The correspondence between the formal statements and Theorem~\ref{thm:main} can be checked by reading \leanfilestatement{} alone; the correctness of the proofs is checked by Lean.

\appendix
\section{Two cases of the enumeration of regular graphs}\label{app:enum}

The proof of Theorem~\ref{thm:main} needs the number $\mathcal N_k$ of $k$-regular graphs on $N=2n$ vertices for $k=n$, asymptotically, and for $k\le 2b$, as an upper bound. Both results are known: they are contained in work of McKay and Wormald \cite{MW,MWdense} and of Liebenau and Wormald \cite[Corollary~1.5]{LW}. For these two cases there are short proofs, which we give so that the proof of Theorem~\ref{thm:main} rests on standard tools only. The methods are not new either: integrals of this kind are evaluated in \cite{MWdense}, and switchings of configurations are used in \cite{MW}.

\subsection{Degree \texorpdfstring{$n$}{n} on \texorpdfstring{$2n$}{2n} vertices}

\begin{proposition}\label{prop:middle}
As $n\to\infty$, with $d=2n-1$ and $p_n=n/d$,
\[
 \mathcal N_n\sim\sqrt2\,\e^{1/4}\,2^{nd}(\pi n)^{-n}\sim\sqrt2\,\e^{1/4}\bigl(p_n^{p_n}(1-p_n)^{1-p_n}\bigr)^{nd}\binom dn^{N}.
\]
\end{proposition}

The number $\mathcal N_n$ is a coefficient of a product, hence an integral over a torus. The integrand is concentrated near two points which play the same role, and near each of them it is a small perturbation of a Gaussian density.

\begin{proof}
The second equivalence is Stirling's formula. For the first, $\mathcal N_n$ is the coefficient of $\prod_vx_v^n$ in $\prod_{u<v}(1+x_ux_v)$. Put $x_v=\e^{\mathrm i\theta_v}$ and $s=\sum_v\theta_v$, and use $1+\e^{\mathrm it}=2\cos(t/2)\,\e^{\mathrm it/2}$. With $\mathbb T=(-\pi,\pi]$ this gives
\[
 (2\pi)^N\mathcal N_n=2^{\binom N2}\int_{\mathbb T^N}F(\theta)\,\dif\theta,\qquad F(\theta)=\e^{-\mathrm is/2}\prod_{u<v}\cos\frac{\theta_u+\theta_v}2 .
\]
The function $F$ is $2\pi$-periodic in each variable, and it is unchanged by the translation $\tau$ which adds $\pi$ to all variables. Let $Q=\{\theta:\ |\theta_v|\le\frac12\text{ for all }v\}$. The sets $Q$ and $\tau Q$ are disjoint, so that
\[
 \int_{\mathbb T^N}F=2\int_QF+\int_{\mathbb T^N\setminus(Q\cup\tau Q)}F .
\]
Put $g_N=(8\pi/(N-2))^{N/2}$.

\emph{Far from the two points.} We show that the last integral is $o(g_N)$. Let $w=\sum_v\cos\theta_v$ and $D=\sum_{u<v}\bigl(1-\cos(\theta_u+\theta_v)\bigr)$. Since $\cos^2(t/2)=1-\frac12(1-\cos t)$, we have $|F|\le\e^{-D/4}$. Moreover $\sum_{u,v}\cos(\theta_u+\theta_v)\le w^2$, whence $2D\ge N^2-w^2-2N$. Let $\eps_0=(1-\cos\frac14)/4$.

If $|w|\le(1-\eps_0)N$, then $|F|\le\exp\bigl(-(\eps_0N^2-2N)/8\bigr)$, and the contribution of this region is $o(g_N)$.

Let $w\ge(1-\eps_0)N$ and $\theta\notin Q$, and let $\mathcal B=\{v:|\theta_v|>\frac12\}$, $m=|\mathcal B|\ge1$ and $g=N-m$. Since $\sum_v(1-\cos\theta_v)\le\eps_0N$, at most $N/4$ vertices have $|\theta_v|>\frac14$. So $m\le N/4$, and the set $\mathcal B_0=\{v:|\theta_v|\le\frac14\}$ has at least $3N/4$ elements. For a pair of vertices outside $\mathcal B$ we have $t=\theta_u+\theta_v\in[-1,1]$ and $|\cos(t/2)|\le\e^{-t^2/8}$; the sum of $t^2$ over these pairs is $(g-2)\sum_{v\notin\mathcal B}\theta_v^2+\bigl(\sum_{v\notin\mathcal B}\theta_v\bigr)^2$. For $u\in\mathcal B$ and $v\in\mathcal B_0$ we have $\frac14\le|t|\le\pi+\frac14$, hence $|\cos(t/2)|\le c=\cos\frac18$. Therefore
\[
 |F|\le c^{3mN/4}\exp\Bigl(-\frac{g-2}8\sum_{v\notin\mathcal B}\theta_v^2\Bigr),
\]
and the integral over the part of the region with a given set $\mathcal B$ is at most
\[
 c^{3mN/4}(2\pi)^m\Bigl(\frac{8\pi}{g-2}\Bigr)^{g/2}\le g_N\,q_N^m,\qquad q_N=4Nc^{3N/4},
\]
because the quotient of the left side by $g_N$ is $\bigl(1+\frac m{g-2}\bigr)^{g/2}\bigl(2\pi\sqrt{(N-2)/(8\pi)}\,c^{3N/4}\bigr)^m$ and the first factor is at most $\e^m$ for $g\ge4$. Summing over the nonempty sets $\mathcal B$ gives at most $g_N\bigl((1+q_N)^N-1\bigr)=o(g_N)$.

Finally $\tau$ maps the region $w\le-(1-\eps_0)N$ to the region $w\ge(1-\eps_0)N$, preserving $F$ and the set $Q\cup\tau Q$.

\emph{Near the origin.} Let $\gamma$ be the law of $N$ independent centred Gaussian variables $\theta_v$ of variance $\sigma^2=4/(N-2)$, and put $r(t)=-\log\cos(t/2)-t^2/8$ and $R=\sum_{u<v}r(\theta_u+\theta_v)$. Since $\sum_{u<v}(\theta_u+\theta_v)^2=(N-2)\sum_v\theta_v^2+s^2$, we have exactly
\[
 \int_QF=g_N\int\ind_Q\,\e^{-R}\,\e^{-s^2/8-\mathrm is/2}\,\dif\gamma .
\]
Under $\gamma$ the variable $s$ is Gaussian with variance $N\sigma^2\to4$, so that $\int\e^{-s^2/8-\mathrm is/2}\,\dif\gamma\to\e^{-1/4}/\sqrt2$. It remains to see that $\ind_Q\e^{-R}\to\e^{-1/2}$ in $L^1(\gamma)$. The power series of $-\log\cos$ has nonnegative coefficients, whence $0\le r(t)-t^4/192\le t^6/192$ for $|t|\le1$; in particular $R\ge0$ on $Q$. With $T=\sum_{u<v}(\theta_u+\theta_v)^4/192$,
\[
 \bigl|\ind_Q\e^{-R}-\e^{-1/2}\bigr|\le\sum_v(2\theta_v)^4+\Bigl|T-\frac12\Bigr|+\sum_{u<v}\frac{(\theta_u+\theta_v)^6}{192}.
\]
The first sum has expectation $48N\sigma^4\to0$ and the last one $O(N^2\sigma^6)\to0$. Finally $\E T=\binom N2\,12\sigma^4/192\to\frac12$, and $\Var T=O(N^3\sigma^8)\to0$, since the terms of two disjoint pairs are independent.

\emph{Conclusion.} We have shown that $\int_QF\sim g_N\,\e^{-3/4}/\sqrt2$, so that $(2\pi)^N\mathcal N_n\sim2^{nd}\sqrt2\,\e^{-3/4}g_N$. Now $(2\pi)^{-N}g_N=(\pi(n-1))^{-n}\sim\e\,(\pi n)^{-n}$.
\end{proof}

\subsection{Small degrees: an upper bound}

\begin{proposition}\label{prop:sparse}
Uniformly for $1\le k\le 2b$,
\[
 \mathcal N_k\le(1+o(1))\,\frac{(Nk-1)!!}{k!^{N}}\,\e^{-(k^2-1)/4}.
\]
\end{proposition}

We use the configuration model and the method of switchings. A configuration without loops and multiple edges is rare; its probability is bounded from above by showing that configurations with a prescribed number of loops and of double edges are at least as numerous as the Poisson heuristic predicts.

\begin{proof}
Take $k$ \emph{half-edges} at each vertex and let $\mathcal K$ be the set of perfect matchings $\sigma$ of the $Nk$ half-edges, regarded as fixed point free involutions; $|\mathcal K|=(Nk-1)!!$. Let $\mathsf L(\sigma)$ be the set of half-edges $a$ such that $a$ and $\sigma a$ are at the same vertex (a loop), and $\mathsf D(\sigma)$ the set of ordered pairs $(a,a')$ of distinct half-edges at one vertex $u$ such that $\sigma a,\sigma a'$ are at one vertex $v\ne u$. Let $\mathcal K_{l,m}$ be the set of $\sigma$ with $|\mathsf L(\sigma)|=2l$ and $|\mathsf D(\sigma)|=4m$; a double edge counts for $1$ in $m$. Labelling in all possible ways the half-edges at each vertex by its neighbours shows that $\mathcal N_k\,k!^{N}\le|\mathcal K_{0,0}|$. Let $\mathsf X(\sigma)$ consist of $\mathsf L(\sigma)$ and of the first entries of the pairs in $\mathsf D(\sigma)$; it is stable under $\sigma$, and $|\mathsf X(\sigma)|\le 2l+4m$ on $\mathcal K_{l,m}$.

\emph{Effect of an exchange.} Let $\sigma,\sigma'\in\mathcal K$ agree outside a set $U$ of half-edges which both map to itself, with $U\cap\mathsf X(\sigma)=\emptyset$. Suppose that $U_0\subset U$ is such that the half-edges of $U_0$ lie on loops of $\sigma'$, and that for $a\in U\setminus U_0$ the edge $\{a,\sigma'a\}$ joins two distinct vertices which are not adjacent in $\sigma$. Then $\mathsf L(\sigma')$ is the disjoint union of $\mathsf L(\sigma)$ and $U_0$, and $\mathsf D(\sigma')$ consists of $\mathsf D(\sigma)$ and of the pairs of $\mathsf D(\sigma')$ with both entries in $U$: a new edge cannot be parallel to an old one.

\emph{Creating a loop.} Let $\sigma\in\mathcal K_{l,m}$, let $a_1\ne a_2$ be half-edges at a vertex $u$ and $c$ a half-edge, and put $x_i=\sigma a_i$, $c'=\sigma c$. Define $\sigma'$ by replacing the edges $\{a_1,x_1\}$, $\{a_2,x_2\}$, $\{c,c'\}$ by $\{a_1,a_2\}$, $\{x_1,c\}$, $\{x_2,c'\}$. We require: $a_1,a_2,c\notin\mathsf X(\sigma)$; $c\notin\{a_1,a_2,x_1,x_2\}$; the vertices of $x_1$ and $c$ are distinct and not adjacent, and so are those of $x_2$ and $c'$; and it does not happen that $c'$ is at the vertex of $x_1$ while $c$ is at the vertex of $x_2$. Then the six half-edges are distinct, the two new edges other than the loop are not parallel to each other (the vertices of $x_1$ and $x_2$ differ, since $a_1\notin\mathsf X(\sigma)$), and $\sigma'\in\mathcal K_{l+1,m}$. There are at least $Nk(k-1)-2|\mathsf X(\sigma)|(k-1)$ admissible pairs $(a_1,a_2)$, and for each of them at most
\[
 |\mathsf X(\sigma)|+4+2k(k+1)+k
\]
half-edges $c$ violate one of the conditions. Conversely, given $\sigma'$, there are $2(l+1)$ choices for $(a_1,a_2)$ on a loop, and at most $(Nk)^2$ for $(x_1,x_2)$; these determine $c,c'$ and $\sigma$. Hence, with $r_1=3|\mathsf X|+4+2k(k+1)+k$, where $|\mathsf X|$ is bounded by $2l+4m$,
\begin{equation}\label{eq:loop}
 |\mathcal K_{l,m}|\,\frac{k-1}2\Bigl(1-\frac{r_1}{Nk}\Bigr)\le(l+1)\,|\mathcal K_{l+1,m}| .
\end{equation}

\emph{Creating a double edge.} Let $\sigma\in\mathcal K_{l,m}$, let $a_1\ne a_2$ be at a vertex $u$ and $a'_1\ne a'_2$ at a vertex $v\ne u$, and put $x_i=\sigma a_i$, $y_i=\sigma a'_i$. Replace the edges $\{a_i,x_i\}$, $\{a'_i,y_i\}$ by $\{a_i,a'_i\}$, $\{x_i,y_i\}$, $i=1,2$. We require: $a_i,a'_i\notin\mathsf X(\sigma)$; $u$ and $v$ are not adjacent; for $i=1,2$ the vertices of $x_i$ and $y_i$ are distinct and not adjacent; and it does not happen both that $x_1,y_2$ are at the same vertex and that $y_1,x_2$ are. Then $\sigma'\in\mathcal K_{l,m+1}$. Among the $(Nk(k-1))^2$ choices of $(a_1,a_2,a'_1,a'_2)$, the proportion violating a condition (including $u=v$) is at most $r_2/(Nk)$, where
\[
 r_2=4|\mathsf X(\sigma)|+3k(k+1)+k .
\]
Given $\sigma'$, there are $4(m+1)$ choices of the ordered pair $(a_1,a_2)$ on a double edge, which determine $a'_1,a'_2$, and at most $(Nk)^2$ choices of $(x_1,x_2)$. Hence, with $|\mathsf X(\sigma)|$ again replaced by its bound $2l+4m$ in $r_2$,
\begin{equation}\label{eq:double}
 |\mathcal K_{l,m}|\,\Bigl(\frac{k-1}2\Bigr)^2\Bigl(1-\frac{r_2}{Nk}\Bigr)\le(m+1)\,|\mathcal K_{l,m+1}| .
\end{equation}

\emph{Conclusion.} Fix an integer $t_0\ge1$ and put $h_k=2k^2+t_0$. For $l,m\le h_k$ both $r_1$ and $r_2$ are $O(k^2+1)$, so that $r_1,r_2\le\eps Nk$ with $\eps=O(N^{-99/100})$, uniformly for $k\le2b$; in particular $\eps k^2\to0$. Let $\alpha=(1-\eps)(k-1)/2$ and $\beta=(1-\eps)(k-1)^2/4$. Iterating \eqref{eq:double} from $(0,0)$ and then \eqref{eq:loop} gives $|\mathcal K_{l,m}|\ge|\mathcal K_{0,0}|\,\alpha^l\beta^m/(l!\,m!)$ for $l,m\le h_k$. The classes are disjoint, hence
\[
 |\mathcal K|\ge|\mathcal K_{0,0}|\,E(\alpha)E(\beta),\qquad E(x)=\sum_{i\le h_k}\frac{x^i}{i!}.
\]
For $0\le x\le k^2/4$ we have $\e^x-E(x)\le 2^{-h_k-1}\e^{2x}\le 2^{-t_0}\e^{x}$, so that $E(x)\ge(1-2^{-t_0})\e^x$. Since $\alpha+\beta=(1-\eps)(k^2-1)/4$ and $t_0$ is arbitrary, we get $|\mathcal K_{0,0}|\le(1+o(1))\,\e^{-(k^2-1)/4}|\mathcal K|$.
\end{proof}

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. Astra~6.3 produced the first manuscripts: it contributed to the search for the proofs, including their main ideas, and to the first version of the text. Claude (Anthropic; the models Opus~5.6 and Sonnet~5.6, used through Claude Code) was then used to merge and rewrite these drafts, to find new proofs of the bounds for the centred moments, the norm, the variance and the concentration, to find short proofs of the two enumeration results of Appendix~\ref{app:enum}, to formalise the main theorem and these two results in Lean, and to read the arguments critically. The author directed the work. No independent expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}